\documentclass[11pt]{article}
\usepackage[margin=1.04in]{geometry}
\usepackage{amsmath,amsthm,amssymb,microtype}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{graphicx,xcolor}
\definecolor{linkink}{RGB}{22,88,107}
\usepackage[colorlinks=true,linkcolor=linkink,citecolor=linkink,urlcolor=linkink]{hyperref}
\hypersetup{pdftitle={The triangle--four-clique boundary at the pentagon and the Schlaefli graph},
 pdfsubject={Original research draft for independent verification},pdfauthor={}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\newcommand{\EE}{\mathbb E}
\title{The triangle--four-clique boundary at the pentagon and the Schl\"afli graph}
\author{}\date{\small Research draft for Proofs and People\quad\textperiodcentered\quad 23 November 2026}
\begin{document}
\maketitle
\par\medskip{\small\noindent\textbf{Offered by Jonathan A. Noel, University of Victoria.} I am giving this draft away under \href{https://creativecommons.org/publicdomain/zero/1.0/}{\underline{CC0}}. If you check, develop and write up the proof, you are welcome to publish the resulting paper under your own names. A personal acknowledgement to me is optional. Please visit \href{https://proofsandpeople.org/\#P000037}{\underline{Proofs and People project P000037}} to join the team or volunteer to coordinate it.\par}\medskip

\vspace{-1.6em}
\begin{abstract}
How few blue four-cliques can a two-coloured graphon have at a prescribed
red triangle density? We give algebraic formulas in a neighbourhood of the
Schl\"afli value $s=41/729$. Below $s$ a minimizer inserts a regular
triangle-free blue kernel inside one class. Above $s$ it inserts a
biregular red kernel across one blue pair. On both sides the class weights
also change. The one-sided slopes are $-320/297$ and $-8/9$. The two
branches have opposite curvatures, and both admit a continuum of distinct
minimizers. Near zero a unique reweighted pentagon with two disjoint
chords gives the answer on at least $[0,10^{-100}]$. At the threshold
$1/9$ for zero blue four-clique density, we determine the incoming
slope. The proofs combine graphon variations, finite polynomial
inequalities and exact arithmetic certificates.
\end{abstract}

\section{The density boundary}
In a red--blue colouring of a large complete graph, suppose a fraction $x$ of
all triples are red triangles. How small can the fraction of blue four-cliques
be? Passing to graph limits makes the constraint exact. A graphon is a
symmetric measurable function $W\colon[0,1]^2\to[0,1]$. After drawing
independent uniform points, colour each pair red with conditional probability
$W$ at that pair, independently given the points. Put
\[
 X(W)=t(K_3,W),\qquad Y(W)=t(K_4,1-W),\qquad
 f(x)=\min\{Y(W):X(W)=x\}.
\]
Thus $X$ and $Y$ are probabilities for labelled samples, with every edge
of the sample in the indicated colour. For a finite simple graph $H$ the
notation $t(H,W)$ means the integral of
$\prod_{ij\in E(H)}W(z_i,z_j)$ over independent coordinates indexed by
$V(H)$. The minimum exists by graphon compactness and continuity in cut
distance. Every constraint $x\in[0,1]$ is feasible, for example by taking
the constant graphon $x^{1/3}$. These conventions agree with the limiting
proportions in large finite graphs \cite[Chapters~9--11]{lovasz}.

Huang, Linial, Naves, Peled and Sudakov determined the upper boundary
for clique and independent-set densities. Their Question~7.1 asks for the
minimizers on the lower boundary \cite{huang}. Our problem is its
$(r,s)=(3,4)$ case, taking blue as the graph. Three points provide the
starting data. At $x=0$ the unique minimizer is the balanced blow-up of a
red five-cycle, with $f(0)=3/25$.
Nikiforov introduced this pentagon as a counterexample to an earlier
conjecture \cite{nikiforov}. Das, Huang, Ma, Naves and Sudakov, and
independently Pikhurko and Vaughan, proved its optimality
\cite{das,pv}. At $x=1/9$ three equal red cliques
attain zero, and every graphon with $Y=0$ has $X\ge1/9$
\cite{das,pv,pst}. Varying the clique weights as
$u,(1-u)/2,(1-u)/2$ for $1/3\le u\le1$ realizes $f(x)=0$ throughout
$[1/9,1]$.

For the interior point put
\[
 s=\frac{41}{729},\qquad t=\frac{320}{6561}.
\]
Parczyk, Pokutta, Spiegel and Szab\'o proved $X+Y\ge s+t$ and
identified the unique extremizer as the balanced blow-up of the blue
Schl\"afli graph \cite[Theorem~1.4 and Section~2]{ppss}.
They also proved nondifferentiability at $s$ and asked about convexity
and concavity \cite[Sections~4.3 and~5.2]{ppss}. Their theorem gives
the supporting line in Figure~\ref{fig:bounds}. The second line comes
from the six-vertex certificate in Section~\ref{sec:interior}.

\begin{figure}[htbp]
\centering\includegraphics[width=.91\linewidth]{figures/density_landmarks.png}
\caption{The positive part of the lower-bound problem, with a short part of the zero interval.
Dots mark the three classical exact values. The vertical bar at $x=1/36$
is the interval in Section~\ref{sec:interior}. The shaded region is excluded by the two
linear inequalities, where $\alpha=13779111203/120000000000$. The horizontal
segment at height zero continues to $x=1$. The widths of our exact intervals
near $0$ and $s$ cannot be read off this plot.}
\label{fig:bounds}
\end{figure}

\section{Exact values and extremal graphons}
The extremal graph changes in a different way on each side of $s$.
In the reference graphon every class is a red clique. To reduce $X$,
one can put blue edges inside a class. To increase $X$, one can put
red edges across a pair of classes originally joined in blue. The next
two theorems show that precisely one such choice suffices on each
side. The sizes of the classes adjust at the same time.

\begin{theorem}\label{thm:exact}
There is $\epsilon>0$ such that $f(x)$ is given by the following
algebraic function for $s-\epsilon<x<s$. In the blue Schl\"afli graph
choose a vertex $o$. Give $o$ weight $a$, each of its ten nonneighbours
weight $b$, and each of its sixteen neighbours weight $c$.
Keep every interclass pair in its original colour. Inside the class of
$o$ take any regular triangle-free blue graphon of conditional degree
$m$; the other classes are red cliques. Define
\begin{align*}
 P={}&a^3+30a^2b+60ab^2+40b^3+240b^2c+480bc^2+256c^3,\\
 Q={}&3840ac^3+1920b^4+3840b^3c+5760b^2c^2+7680bc^3+2880c^4,\\
 x={}&P-3a^2(a+10b)m+3a^3m^2,\qquad y=Q+960a^2c^2m.
\end{align*}
Set $c=(1-a-10b)/16$. For fixed $x$ let $m$ be the root of the
equation for $x$ near zero. Evaluate $y$ at the stationary point in
$(a,b)$ tending to $(1/27,1/27)$ as $x\uparrow s$. This stationary
point is unique locally. Then $f(x)=y$, and every minimizer has the
structure above, up to weak isomorphism.
\end{theorem}

There is an ordinary finite-step example for each such $x$. Split the
distinguished class in half and give its cross pairs blue probability
$2m$. There are also a continuum of distinct extremal graphons and an
extremal graphon of infinite operator rank. At $s$ itself the minimizer
is unique.

\begin{theorem}\label{thm:right-exact}
For all sufficiently small $x-s>0$, choose one blue edge $ij$ of the
Schl\"afli graph. Give its two endpoint classes weight $a$, its five
common red neighbours weight $b$, the ten vertices blue-adjacent to
just one endpoint weight $c$, and its ten common blue neighbours weight
$d$. Thus $2a+5b+10c+10d=1$. The only changed pair is $ij$.
Its red kernel can be any biregular bipartite graphon of density $p$;
in particular the constant $p$ suffices. Write $P(w)$ and $Q(w)$ for
the red triangle and blue four-clique densities of the original
template at these weights. Then the exact value is
\[
 X=P(w)+30a^2b\,p+6a^3p^2,\qquad
 f(X)=Q(w)-720a^2d^2p .
\]
At a prescribed $X$, eliminate $d$ by the mass constraint and take the
small root for $p$ in the equation for $X$. Use the stationary point
of the second expression in the three remaining weight variables that
tends to the balanced weights as $X\downarrow s$. It is locally unique.
Every minimizer has this form, up to weak isomorphism.
\end{theorem}

In Theorem~\ref{thm:right-exact}, the two polynomials are explicitly
\[
 P(w)=\sum_{i,j,k}w_iw_jw_k R_{ij}R_{jk}R_{ki},
 \qquad Q(w)=24\sum_{K\in K_4(B)}\ \prod_{i\in K}w_i,
\]
where $B$ is the blue adjacency matrix and $R=J-B$. All class indices,
including repetitions, are allowed in the sum for $P$. Thus the same
finite graph determines both algebraic answers.

\begin{figure}[!t]
\centering\includegraphics[width=.97\linewidth]{figures/schlaefli_changes.png}
\caption{Two changes to the 27-class graphon. Rust and pale blue denote the
original red and blue blocks. The outlined gold squares mark the changed blocks.
The classes are drawn at equal widths to make the changes visible. In the
extremizers their widths are the weights in the theorems. The lower squares
magnify examples of the allowed kernels. On the left the two halves form a
bipartition with blue degree $m$. On the right all red row and column
means equal $p$ for $0\le z\le\min(p,1-p)$. The two marked off-diagonal
squares are transposes. The line labels $a_i,b_i,c_{ij}$ are defined in
Section~\ref{sec:rooted}.}
\label{fig:schlaefli}
\end{figure}

The first derivatives have a direct counting interpretation. At balanced
weights a small change $dm$ inside one class gives
$dX=-33\,dm/27^3$ and $dY=960\,dm/27^4$.
A change $dp$ across one blue pair gives
$dX=30\,dp/27^3$ and $dY=-720\,dp/27^4$. For instance, a new red edge
across the pair extends to a red triangle in five classes, with six
orderings per choice. First-order changes in the weights contribute
zero because the template is vertex-transitive and the weight changes
sum to zero. The ratios give the two slopes below. Deciding which
perturbations attain them on a whole interval requires the higher-order
analysis.
\begin{theorem}\label{thm:sides}
As $d\downarrow0$,
\begin{align*}
 f(s-d)&=t+\frac{320}{297}d-\frac{1142496}{153065}d^2+O(d^3),\\
 f(s+d)&=t-\frac89d+\frac{216}{25}d^2-\frac{42206913}{5000}d^3+O(d^4).
\end{align*}
\end{theorem}

It follows that the analytic branch is strictly concave immediately
to the left of $s$ and strictly convex immediately to its right. In
particular the lower boundary has neither global convexity nor global
concavity. Both intervals have positive width. Their largest widths
remain undetermined.

\paragraph{Two other parts of the boundary.}
At the pentagon the answer is explicit on $0\le x\le10^{-100}$.
The graphon has five weights $(A,B,B,A,C)$ around the blue cycle of
between-class pairs, with a common red probability on two disjoint pairs
of that cycle. Theorem~\ref{thm} gives a two-variable formula for the
exact value. It starts as
\[
 f(x)=\frac3{25}-\frac85x+\frac{85}{6}x^2+\frac{10675}{27}x^3+O(x^4).
\]
For example, at the rational input $x=10^{-100}$ the formula specifies
a unique real algebraic value of $f(x)$. At the other end of the positive
boundary Section~\ref{sec:zero} gives
\[
 f(1/9-h)=\frac83(\sqrt2-1)h+O(h^2)\qquad(h\downarrow0).
\]
This is an exact derivative. The values of $f$ on an interval immediately
below $1/9$ remain undetermined.

\paragraph{Where the constructions end.}
The two-chord pentagon loses first-order optimality at a point in
$(0.00113331,0.00113335)$, and it fails at $x=1/882$
(Appendix~\ref{ap:cutoff}). The two stationary Schl\"afli constructions
can also be continued beyond their proved neighbourhoods. On the left
the mean internal blue density reaches the triangle-free maximum $1/2$
at $x\in(0.05525018,0.05525019)$. On the right the opened pair becomes
entirely red at $x\in(0.05769108,0.05769109)$. These are limits for
the specified continuations. A competing graphon could become optimal
earlier in any of the three cases.

\subsection*{How the reductions work}
A graphon close to a finite step graphon in cut distance can have a
small set of vertices with a very different neighbourhood. Such
vertices matter for a sharp local boundary, especially when
comparing cubic terms. The first task is to rule them out.
A change of the sampling measure gives an equation for the
triangle and four-clique densities rooted at each vertex. A polynomial
inequality in its mean degrees to the template classes shows that
every root has a profile close to an actual template row. We can
then reassign the classes and vary individual pairs to force all
blocks with a strict derivative sign to keep their original colour
(Sections~\ref{sec:rooted} and~\ref{sec:local}).

On the left, replacing the blue kernel inside a class by a regular
triangle-free one controls all the additional terms by nonnegative
triangle counts and degree variances. Minimizing the resulting
quadratic expression chooses a single class (Section~\ref{sec:left}).
On the right, two blue edges in opposite positions of a blue
four-clique already incur a quadratic cost. Many supports avoid
this cost. A cubic inequality separates a single changed pair from
all the remaining supports. The estimates retain the mass on the
other pairs as a factor, even when it is much smaller than the
mass on the largest pair (Sections~\ref{sec:quad} and~\ref{sec:cubic}).
The finite certificates and their reproduction instructions are
described in Appendix~\ref{ap:checks}.

\section{The rooted inequalities}\label{sec:rooted}
Let $B$ be the blue Schl\"afli adjacency matrix and $R=J-B$ the
red matrix, with ones on its diagonal. One description labels its
vertices by the 27 lines on a smooth cubic surface and joins skew
lines in blue \cite{brouwer}. The argument uses just the explicit
adjacency rules in the checker. Write $W_S$ for the balanced red
step graphon with matrix $R$.

For an explicit labelling use $a_i,b_i$ for $1\le i\le6$ and
$c_{ij}$ for $1\le i<j\le6$. Distinct lines of the same family $a$ or
$b$ are skew. The lines $a_i$ and $b_j$ meet precisely when $i\ne j$.
A line $a_i$ or $b_i$ meets $c_{jk}$ precisely when $i\in\{j,k\}$.
Two distinct lines $c_{ij},c_{kl}$ meet precisely when their index
pairs are disjoint. A line meets ten others and is skew to sixteen.
These rules give the matrices in Figure~\ref{fig:schlaefli} and in
each certificate. In the red matrix we set the diagonal to one to
make every class a red clique.

\begin{lemma}\label{lem:schlaefli-profile}
Let $B$ be the adjacency matrix of the Schl\"afli graph on the $27$
lines of a cubic surface, with adjacency for skew lines. Put $R=J-B$.
For $q\in[0,1]^{27}$ write $p=\mathbf 1-q$ and
$K(q)=\sum_{\{i,j,k\}\in K_3(B)}q_iq_jq_k$. For each of the pairs
$(C,D)=(320,88),(72,24)$,
\[
 \Phi(q)=C(p^{\mathsf T}Rp-41)+D(K(q)-160)\ge0.
\]
Equality holds precisely when $q$ is one of the rows of $B$.
\end{lemma}

\begin{proof}
Suppose two fractional coordinates correspond to distinct nonadjacent
vertices of $B$. Vary them with fixed sum until at least one reaches a
boundary. The restriction of $\Phi$ to this segment is affine: the
quadratic terms in the two coordinates sum to $C(p_i+p_j)^2$, and
no blue triangle contains both. The segment's endpoints each have fewer
fractional coordinates. It therefore suffices to prove the inequality
when the fractional coordinates span a blue clique. For equality in the
induction, both endpoints would have to be optimal rows of $B$ differing
in at most two coordinates. Distinct rows differ in more than two
coordinates, as is checked below.

The standalone integer checker \texttt{schlaefli\_profile.cpp} constructs
$B$ from the six double-six pairs and fifteen unordered pairs, using the
usual incidence rules for the lines of a cubic surface. It enumerates
all $2^{27}$ corner values, with precisely $27$ zero corners, the rows of
$B$. For $(320,88)$ there are $459$ additional corners of value at most
$3C/2$, all of value $320$. For $(72,24)$ there are $432$ additional
such corners, all of value $72$. All $288$ maximal cliques of $B$ have
size at most six.

Restrict to a maximal-clique face, freezing the other coordinates at
zero or one. For independent Bernoulli coordinates with means $q_i$,
the expectation of $\Phi$ exceeds $\Phi(q)$ by precisely
$C\sum q_i(1-q_i)\le 3C/2$, since the only pure square terms have
coefficient $C$. Consequently any such face without a corner of value
at most $3C/2$ is strictly positive.

On each remaining face the checker verifies nonnegativity of all tensor
Bernstein coefficients of degree two in each coordinate. The Bernstein
basis on $[0,1]$ consists of the nonnegative polynomials
$\binom{d}{j}u^j(1-u)^{d-j}$, which sum to one. Tensor products have
the same two properties on a box \cite{farouki}. A coefficient
with $k$ middle indices is the average of the $2^k$ corner values
consistent with the fixed indices, minus $Ck/2$. This follows by
linearity from the pure square terms and the remaining multilinear
polynomial. The checks thus involve integer corner sums only. Finally
a point in the relative interior of any positive-dimensional subface
has positive Bernstein weights at each of its vertices. Since two
adjacent vertices cannot both be rows of $B$, equality is impossible
there.
\end{proof}

\section{Localization at the balanced Schl\"afli graph}\label{sec:local}
We use $\lambda_L=320/297$ and $\lambda_R=8/9$. Suppose a sequence of
global minimizers of differentiable functions of $(X,Y)$ tends in cut
distance to $W_S$, and their first variations are those of $Y+\beta X$.
The following observations identify the pairs whose colours can change.
They apply to each of the two penalized objectives below.

After relabeling, cut convergence to this zero-one step graphon gives
$L^1$ convergence: on each of the $27^2$ blocks the discrepancy has a
constant sign. Write $T_z,Q_z$ for the rooted red triangle and blue
four-clique densities at $z$. Similarly let
\[
 T_{zw}=\int W(z,v)W(w,v)\,dv,\qquad
 Q_{zw}=\iint(1-W(u,v))\prod_{j\in\{z,w\}}
 (1-W(j,u))(1-W(j,v))\,du\,dv .
\]
Changing the sampling measure by the factor $1+\eta g$, with $g$
bounded and mean zero and $\eta$ of either sign, gives, almost everywhere,
\[
 3\beta T_z+4 Q_z=3\beta X+4Y .
\]
Changing the edge kernel gives $3\beta T_{zw}-6Q_{zw}\le0$ wherever
$W(z,w)>0$, and the reverse inequality wherever $W(z,w)<1$. Indeed one
can test decreases proportional to $W$ and increases proportional to
$1-W$ on arbitrary symmetric measurable sets.

For pairs of ordinary vertices in the balanced template the counts are
\[
\begin{array}{c|rrr}
 &\text{same class}&\text{blue pair}&\text{distinct red pair}\\ \hline
 27T_{zw}&11&5&3\\
 27^2 Q_{zw}&160&60&48\\
 2Q_{zw}/T_{zw}&320/297&8/9&32/27 .
\end{array}
\]
Here $27^2Q_{zw}$ counts ordered blue edges among the common blue
neighbours of the two classes. Already before refining the partition,
these approximations hold on all but $o(1)$ of the pairs: Markov's
inequality gives $L^1$-close rows at all but $o(1)$ of the vertices.
The edge inequality on almost-full diagonal red blocks and on
almost-empty blue blocks therefore gives
$\lambda_R-o(1)\le\beta\le\lambda_L+o(1)$. No bound on $\beta$ is
needed to take these ratios, since both relevant codegrees stay positive.

For an arbitrary root $z$, let $q_i$ be its mean blue degree into
the $i$th template class. Replacing only the edges away from $z$ by
template edges introduces $o(1)$ error in $T_z,Q_z$ uniformly in $z$,
by telescoping and the global $L^1$ estimate. Hence they equal, up to
uniform $o(1)$, $p^{\mathsf T}Rp/27^2$ and $6K(q)/27^3$, with
$p=\mathbf1-q$ as in Lemma~\ref{lem:schlaefli-profile}. After
normalizing, the rooted equality at either endpoint for $\beta$ is
the equality case of that lemma. For intermediate $\beta$ the
unnormalized excess is a convex combination of the two nonnegative
endpoint excesses. Compactness and their common equality set imply
that almost every root profile is uniformly $o(1)$ from a row of $B$.

Assign each root to its closest row. The new classes have weights
$1/27+o(1)$, since all but $o(1)$ of the points in each original
class have the corresponding profile. In these classes the $L^1$
row errors are uniformly $o(1)$, owing to the zero-one entries of the
template. The displayed codegree and common-neighbour counts now hold
uniformly up to null sets. In particular every distinct originally red
pair is completely red. Along any subsequence with limiting
$\beta>\lambda_R$, every originally blue pair is completely blue.
Along any subsequence with limiting $\beta<\lambda_L$, every class
interior is completely red. These assertions follow from strict signs
in the edge inequality.

\section{Selecting and realizing the left branch}\label{sec:left}

\subsection{The finite optimization to the left of the Schl\"afli point}

Let $n=27$, let $R$ be the adjacency matrix of the red template including its loops, and set $B=\mathbf1\mathbf1^{\mathsf T}-R$. The row sums of $R$ and $B$ are $11$ and $16$, respectively. Write $s=41/729$, $t=320/6561$, and $\lambda_0=320/297$. Let $w_i$ be the class weights, and let $m_i$ be the blue density inside class $i$. For the canonical graphons of the reduction (regular triangle-free blue kernels inside the classes), put $x(w,m)=X$ and $y(w,m)=Y$. Then
\begin{align*}
 x(w,m)&=x(w,0)-3\sum_i w_i^2(Rw)_i m_i+3\sum_i w_i^3m_i^2,\\
 y(w,m)&=y(w,0)+12\sum_i w_i^2m_i\sum_{\{j,k\}\in E(B[N_B(i)])}w_jw_k
             +6\sum_{\{i,j\}\in E(B)}w_i^2w_j^2m_im_j .
\end{align*}
Here $x(w,0)$ and $y(w,0)$ are obtained by counting red ordered triples and blue ordered quadruples in the weighted template. Every sufficiently small $m_i\geq0$ is realizable by using a balanced bipartite blue kernel of cross density $2m_i$ inside class $i$.

For $h>0$ sufficiently small consider the auxiliary objective
\[
 L_h=y+(\lambda_0+h)x+16(x-s)^2.
\]
We find its minimum over a small fixed neighborhood of the balanced weights and $m=0$. Set $v_i=nw_i-1$, so $\sum_i v_i=0$, and $\alpha=33/n^3=11/6561$. The linear part of $x-s$ is $-\alpha\sum_i m_i$. Subtract $t+(\lambda_0+h)s$ from $L_h$ and multiply by $n^4$. The resulting polynomial has linear term $-n^4\alpha h\sum_i m_i$ and quadratic term at $h=0$
\[
 v^{\mathsf T}Av+v^{\mathsf T}Mm+m^{\mathsf T}Cm+16\theta\Big(\sum_i m_i\Big)^2,
 \qquad \theta=n^4\alpha^2=121/81.
\]
To specify the matrices let $N_{ij}=N_B(i)\cap N_B(j)$, and let $e_B(S)$ count unordered edges within $S$. Expansion of the two density polynomials gives
\begin{align*}
 A_{ij}&=3\lambda_0 nR_{ij}(R^2)_{ij}+12 B_{ij}e_B(N_{ij}),\\
 M_{ji}&=-3\lambda_0 n R_{ij}+12B_{ij}|N_{ij}|,
 & C&=3\lambda_0 n I+3B.
\end{align*}
The first-order terms in $m_i$ from $y+\lambda_0 x$ cancel since each blue neighborhood spans $80$ edges and $12\cdot80=3\lambda_0 n\cdot11$. The same cancellation removes the two terms arising from the variation of the factor $w_i^2$ in $M$. The omitted terms are $O(z^3+hz^2)$, where $z=\|v\|+\|m\|$.

Write $P=I-\mathbf1\mathbf1^{\mathsf T}/n$, $Z=-A^{-1}PM/2$, and $D=C+M^{\mathsf T}Z/2$. The eigenvalues of $A$ are $102720/11,12000/11,5520/11$ with multiplicities $1,6,20$. In particular $A$ is positive definite. It commutes with $P$, and completing the square on $\sum v_i=0$ gives
\[
 (v-Zm)^{\mathsf T}A(v-Zm)+m^{\mathsf T}Dm+16\theta\Big(\sum_i m_i\Big)^2.
\]
The entries needed here are
\[
\begin{array}{c|rrr}
 &i=j&i\ne j,\ R_{ij}=1&B_{ij}=1\\ \hline
 Z_{ij}&3439/15525&2261/31050&-1843/31050\\
 D_{ij}&-126944/11385&11552/1035&24769/11385
\end{array}
\]
The checker \texttt{verify\_left\_schlaefli.py} checks the matrix entries, eigenvalues, orbit sizes and polynomials below by exact arithmetic on the $27$ lines.

Denote the diagonal entry of $D$ by $d_0$. Both off-diagonal entries exceed $d_0$, so for $m\ge0$ with prescribed sum $M_0>0$ the unique minimizers of $m^{\mathsf T}Dm$ are the vectors $M_0e_i$. The minimum is $d_0 M_0^2$. Since $d_0+16\theta>0$, the completed quadratic form controls $z^2$ throughout the cone. Thus any minimizer in a sufficiently small fixed closed neighborhood of the origin satisfies $z=O(h)$, by comparison with the objective at zero. After division of the variables by $h$, every accumulation point minimizes the limiting quadratic plus the linear term $-n^4\alpha\sum m_i$. Up to a symmetry of the template this point has $m=Me_0$, $v=ZM e_0$, where
\[
 M=\frac{n^4\alpha}{2(d_0+16\theta)}.
\]
At this point the limiting partial derivative in each inactive coordinate $m_i$ is $2M(D_{i0}-d_0)>0$. Uniform convergence of derivatives of the rescaled polynomials on bounded sets forces each of these coordinates to be exactly zero at the minimizer for all sufficiently small $h$. On the remaining face the Hessian in $(v,m_0)$ is positive definite, by the completed-square formula. The implicit function theorem gives a unique analytic stationary branch there, and the preceding compactness argument proves that it is the minimum up to the choice of the active class.

The stabilizer of the active class has three orbits, consisting of that class, its ten other red neighbors, and its sixteen blue neighbors. The uniqueness on the face forces the weights to be constant on each of these orbits. Denote the three weights by $a,b,c$ respectively, so $a+10b+16c=1$, and write $m=m_0$. The resulting density polynomials are
\begin{align*}
 x_0={}&a^3+30a^2b+60ab^2+40b^3+240b^2c+480bc^2+256c^3,\\
 y_0={}&3840ac^3+1920b^4+3840b^3c+5760b^2c^2+7680bc^3+2880c^4,\\
 x={}&x_0-3a^2(a+10b)m+3a^3m^2,\qquad
 y=y_0+960a^2c^2m.
\end{align*}
Consequently the exact curve can be evaluated from the unique solution, near $(a,b,c,m)=(1/27,1/27,1/27,0)$, of the three stationarity equations for $L_h$ after eliminating $c$. For a prescribed $x=s-\delta$ one can instead eliminate $c$ and take the small root of the quadratic equation for $m$, then set the two partial derivatives of $y$ with respect to $a,b$ equal to zero. This selects the same analytic branch: $\partial_m x=-\alpha$ at the origin, and the quadratic form in the remaining weight directions for the restricted objective is positive definite there.

On this branch $\delta=\alpha Mh+O(h^2)=(153065/2613088)h+O(h^2)$. In particular the triangle density covers an interval immediately below $s$. Subtracting the penalty from the completed square and using $m=\delta/\alpha+O(\delta^2)$ gives
\[
 y=t+\frac{320}{297}\delta-\frac{1142496}{153065}\delta^2+O(\delta^3).
\]
The negative quadratic coefficient is $d_0/\theta$. More explicitly the class weights have expansions
\[
 m=\frac{6561}{11}\delta+O(\delta^2),\qquad
 (a,b,c)=\tfrac1{27}(1,1,1)+\delta
 \left(\frac{30951}{6325},\frac{20349}{12650},-\frac{16587}{12650}\right)+O(\delta^2).
\]

\subsection{The lower bound for arbitrary graphons}
Take the finite minimizer $W_h$ above, with $x_h=X(W_h)=s-O(h)$.
Let $H_h(W)=Y+(\lambda_L+h)X+16(X-s)^2$. The finite minimization
gives $H_h(W_h)<t+(\lambda_L+h)s$. For instance, at fixed balanced
masses the derivative in any one internal blue mean is strictly negative
when $h>0$. Choose $M=h^{-1/2}$ and minimize globally
\[
 J(W)=H_h(W)+M(X-x_h)^2.
\]
Such a graphon exists by compactness and continuity. For any sequence
$h\downarrow0$ and any choice of global minimizers we have
$J(W)\le J(W_h)<t+(\lambda_L+h)s$. This first forces $X\to s$.
Every subsequential graphon limit then has $Y\le t$, so the
equality characterization of \cite{ppss} gives convergence to $W_S$.

In this application the first-variation coefficient obeys a stronger
lower bound. Put $D=X-s$, $D_h=x_h-s$ and $\lambda=\lambda_L+h$.
The inequality $X+Y\ge s+t$ gives
\[
 0>(\lambda-1)D+16D^2+M(D-D_h)^2.
\]
Thus $D<0$. If $z=-MD$ and $z_h=-MD_h=O(\sqrt h)$ then
$(z-z_h)^2\le(\lambda-1)z$, giving $z\le\lambda_L-1+o(1)$.
Consequently
\[
 \beta=\lambda+32D+2M(D-D_h)\ge 2-\lambda_L-o(1)>\lambda_R
\]
with a fixed positive gap for small $h$. Localization fixes every
interclass pair. Write $U_i$ for the internal blue kernel and $m_i$
for its mean. Denote by $W'$ the graphon with the same part masses
and means, and regular triangle-free kernels inside its classes.
Such kernels exist because the means are $o(1)$.

Let $V_i$ be the variance of the degree in $U_i$ and abbreviate
$t_k(U_i)=t(K_k,U_i)$. Counting by repetitions of class indices gives
\begin{align*}
 X(W)-X(W')&=\sum_iw_i^3(3V_i-t_3(U_i)),\\
 Y(W)-Y(W')&=\sum_i\left(4w_i^3(Bw)_i t_3(U_i)+w_i^4 t_4(U_i)\right).
\end{align*}
For the first equality expand a red triangle within a class as
$1-3m_i+3\int d_{U_i}^2-t_3(U_i)$. The second counts a blue triangle
inside the class extended by a blue neighbour, and an entirely internal
blue four-clique. With
$\lambda'=\lambda+16(X(W)+X(W')-2s)=\lambda_L+o(1)$, we obtain
\[
 H_h(W)-H_h(W')=\sum_i w_i^3
 \big[3\lambda' V_i+(4(Bw)_i-\lambda')t_3(U_i)+w_i t_4(U_i)\big]\ge0,
\]
because $(Bw)_i\to16/27$. The finite minimum for the parameters
of $W'$ is $H_h(W_h)$. Therefore
\[
 H_h(W_h)\ \ge\ J(W)\ \ge\ H_h(W)\ \ge\ H_h(W')\ \ge\ H_h(W_h).
\]
All inequalities are equalities. This holds for all sufficiently small
$h$, since the argument applies to any sequence of minimizers.
Every minimizer has the optimal weights and means, and the internal
blue kernels are regular and triangle-free. Conversely any such
choice gives the same $X,Y$. At $X=x_h$ the part of $J$ that can vary is
exactly $Y$. Inverting $h\mapsto x_h$ proves Theorem~\ref{thm:exact}.

\paragraph{Multiplicity of extremal graphons.}
For each triangle density on this left-hand interval, the same class weights and $m$ give a continuum of pairwise non-weakly-isomorphic extremizers. To see this, split the active class into four equal pieces, two on each side of a bipartition. On the four cross pairs set the blue densities to $2m+z$ on the diagonal and $2m-z$ off the diagonal, for $0\le z\le m$. This gives a regular triangle-free blue kernel of degree $m$ for each $z$. Its nonzero operator eigenvalues are $\pm m$ and $\pm z/2$ (discarding zeros), so its four-cycle density is $2m^4+z^4/8$. For a blue four-cycle with at most three vertices in the active class, the edges between its vertices inside that class form a forest. Their density depends only on $m$ by successive leaf integrations. All other factors are fixed by the template. Hence the full blue four-cycle density varies strictly with $z$, distinguishing the extremizers.

There is also a zero-one extremizer of infinite operator rank. Identify each side of a balanced bipartition of the active class with the unit circle, and put a blue edge from a point $t$ on the first side to a point $u$ on the second exactly when $u-t\pmod1\in[0,2m]$. This graphon is again regular and triangle-free. Its cross-block operator is, up to a constant factor, convolution by the indicator of a proper interval on the circle. This indicator has infinitely many nonzero Fourier coefficients. Consequently the cross block, and hence the full blue graphon, has infinite rank. Such a graphon cannot be weakly isomorphic to a finite-step graphon.

\paragraph{A realizability cutoff for the left construction.}
The analytic branch of weights described above continues with strictly decreasing $x$ throughout $0\le m\le1/2$. A triangle-free graphon has edge density at most $1/2$ by Mantel's theorem, so this continuation reaches its smallest feasible density at $m=1/2$. The cutoff $x_{\rm cap}$ is an algebraic number satisfying
\[
 0.05525018<x_{\rm cap}<0.05525019.
\]
In particular $221/4000$ lies beyond the feasible range of this branch. This conclusion concerns the construction. It permits a different construction to become globally optimal earlier.

Here are details of the continuation check. Write $k=b/a$, $l=c/a$, $T=1+10k+16l$ and use the homogeneous polynomials $X,Y$ in $a,b,c$ displayed above. Put $\ell=-Y_m/X_m$ and $d_z=(Y_z+\ell X_z)/n_z$, for $(n_a,n_b,n_c)=(1,10,16)$. Evaluating at $(a,b,c)=(1,k,l)$, the two equations for the weights are $d_a-d_b=d_a-d_c=0$. Clearing the common denominator $1+10k-2m$ gives two polynomials $G$ in $(k,l,m)$. The actual density is $X(1,k,l,m)/T^3$.

The script \texttt{verify\_left\_endpoint.py} partitions $[0,1/2]$ into one hundred equal intervals and verifies the branch by rational arithmetic. In each interval it takes a rational approximate solution $z$ at the midpoint and uses $I=G_{(k,l)}(z,m_{\rm mid})^{-1}$. On the max-norm box of radius $1/200$ centered at $z$ the Newton map $P(e)=e-I G(z+e,m)$ has Lipschitz constant $K<1$. The script verifies $r=\sup\|P(0)\|_\infty/(1-K)<1/200$ and that the previous box's solution at the common endpoint is within the new box. Rational coefficient bounds also give $\|(k,l)'\|_\infty\le\sup\|P_m\|_\infty/(1-K)$ and certify that $d(X/T^3)/dm<0$ along the branch. A final contraction at $m=1/2$ uses radius $10^{-10}$ and produces the displayed enclosure.

In fact none of the other $26$ internal blue means becomes favorable to first order before saturation. For a part of weight $b$ or $c$, respectively, opening an internal blue mean has derivative in $Y+\ell X$ equal to a positive factor $3w_i^2a^2/H$ times
\[
 4(24k^2+32kl+24l^2)H-320l^2(1+2k+8l),\qquad
 [4(10l+10k^2+30kl+30l^2)+2m]H-320l^2(5k+6l),
\]
where $H=1+10k-2m$. Both polynomials vanish at $m=0$. Implicit differentiation of $G=0$ and enclosure on the same one hundred boxes certify that their derivatives along the branch are positive on $[0,1/2]$.

\section{The right-hand quadratic form}\label{sec:quad}

\subsection{The quadratic term to the right of the Schl\"afli point}

Write $n=27$, $X_0=41/729$, $Y_0=320/6561$, $\lambda_R=8/9$, and
$F=Y+\lambda_R X$. Let $B$ be the blue adjacency matrix of the template,
with zero diagonal, and let $E=E(B)$. Consider graphons for which the
originally red cells remain red. On each originally blue cell
$e=ij$ let $U_{ij}$ be its red kernel, $m_e$ its mean and
$d_{ij}(z)=\int U_{ij}(z,z')\,dz'$ its row degree at a point in class $i$.
Use probability measures within each class. Put
\[
 w_i=(1+v_i)/n,\qquad S=\sum_{e\in E}m_e,\qquad
 D_i=\sum_{j\in N_B(i)}d_{ij},\qquad
 V=\sum_i\operatorname{Var}(D_i).
\]
All error estimates below are uniform when
$\|v\|+\max_i\|D_i\|_\infty=o(1)$, as given by the localization.
In particular
$\sum_i\int D_i^2=V+\sum_i(\sum_jm_{ij})^2\le V+4S^2$,
where $m_{ij}=0$ off $E$.

Let $Q(v,m)=v^{\mathsf T}Av+2v^{\mathsf T}Cm+m^{\mathsf T}Hm$ be the
quadratic part of $n^4(F-F_0)$ for kernels constant on each cell, where
$F_0=Y_0+\lambda_RX_0$. Then for arbitrary kernels
\begin{align}
 n^4(F-F_0)&\ge Q(v,m)+72V-o(1)(\|v\|^2+S^2+V),\label{eq:right-kernel-bound}\\
 X-X_0&=30S/n^3+O(\|v\|^2+S^2+V).\label{eq:right-x}
\end{align}
We give the counting details because a triangle of three sparse kernels
need not have density $o(S^2)$.

On every originally blue $K_4$, apply the lower Bonferroni inequality
to its six edge factors $1-U$, retaining all terms through degree three.
The inequality holds pointwise for factors in $[0,1]$, by independently
sampling six Bernoulli variables. The expansion for red triangles is exact.
All terms with at most one changed edge are identical to those for
constant kernels. So are terms with two disjoint changed edges.
At the balanced weights the remaining terms of degree two, those with
a common endpoint in class $i$, sum to $72\int D_i^2$.
Indeed, two changed edges from class $i$ to the same class $j$
contribute $3n\lambda_R\int d_{ij}^2=72\int d_{ij}^2$ in the scaled
red-triangle count. For distinct endpoint classes $j,k$ joined in red,
the coefficient of $\int d_{ij}d_{ik}$ is $6n\lambda_R=144$.
When $jk$ is blue, the blue triangle $ijk$ extends in exactly six ways
to a blue $K_4$, and the coefficient is $24\cdot6=144$.
The common-neighbor count follows directly from the adjacency matrix.
Subtracting the same calculation for constant kernels leaves $72V$.
At unequal weights, the resulting coefficient errors are
$O(\|v\|)(V+S^2)$, since all row degrees are nonnegative.

A triple of changed edges in an old blue $K_4$ forms a triangle, a path
or a star. At balanced weights each triangle on classes $i,j,k$ contributes
$+6n\lambda_R=144$ times its kernel triangle density to the scaled
red-triangle count and $-24\cdot6=-144$ times the same density to the
blue count. At unequal weights the uncancelled term is
$O(\|v\|)(V+S^2)$, since any triangle density is at most the density
of a wedge in it. Write $\rho=\max_i\|D_i\|_\infty$.
Every star term is at most $\rho\int D_i^2$. For a path whose middle
edge lies between classes $i$ and $j$, its density is bounded by
\[
 \int U_{ij}(z,z')D_i(z)D_j(z')\,dz\,dz'
 \le \tfrac12\rho\left(\int D_i^2+\int D_j^2\right),
\]
by $2ab\le a^2+b^2$ and the row and column degree bounds.
All such terms together are $O(\rho)(V+S^2)$. The finite polynomial
in the weights and block means contributes Taylor error
$O((\|v\|+S)^3)$. This proves \eqref{eq:right-kernel-bound}.
For \eqref{eq:right-x}, the mass-linear term vanishes by transitivity.
Each member of $E$ has five common red neighbors including any eligible
diagonal entries, giving the linear coefficient $6\cdot5/n^3$.
Every higher term with two or more changed edges is bounded by the
wedge estimate above.

Here are the matrices for the finite calculation. Write $J$ for an
all-ones matrix of the indicated size. For $e=ij$ let
$c_{ke}=B_{ki}+B_{kj}$, and define $T_{ef}$ to equal one if the two
edges are opposite in a blue $K_4$, and zero otherwise. Direct counting gives
\[
 A=576I+216J+144B,\qquad C_{ke}=72(1-c_{ke}),\qquad
 H_{ef}=\begin{cases}
 144&e=f,\\
 72&e,f\text{ distinct and incident},\\
 12T_{ef}&e,f\text{ disjoint}.
 \end{cases}
\]
Put $L_{ke}=(27c_{ke}-28-54\mathbf1_{k\in e})/216$.
Then $\mathbf1^{\mathsf T}L=0$ and $(I-J/n)(AL+C)=0$.
Using $B^2=8I+8J+2B$ gives $A\succeq288I$ on $\mathbf1^\perp$.
The entrywise identity $H+C^{\mathsf T}L=(32/3)J+12T$
can also be checked by the accompanying finite verification.
Consequently
\[
 Q(v,m)=(v-Lm)^{\mathsf T}A(v-Lm)
       +\tfrac{32}{3}S^2+12m^{\mathsf T}Tm.
\]
Since $m\ge0$, the right-hand side controls $\|v\|^2+S^2$ from below
by a positive constant multiple. In particular
\eqref{eq:right-kernel-bound} is coercive also in $V$.

For the matching upper expansion, choose one $e\in E$, put $m_e=S$,
put all other means equal to zero, and take $v=Lm$. Constant kernels
realize these parameters, with $V=0$ and $m^{\mathsf T}Tm=0$.
The ordinary polynomial expansion yields $n^4(F-F_0)=(32/3)S^2+O(S^3)$.
Equation \eqref{eq:right-x} and the inverse function theorem allow all
sufficiently small positive $X-X_0$. For any matching sequence of
cleaned competitors, coercivity gives
$\|v\|^2+S^2+V=O((X-X_0)^2)$, so
$S=(n^3/30)(X-X_0)+O((X-X_0)^2)$.
Substitution into \eqref{eq:right-kernel-bound} gives the same quadratic
coefficient $(32/3)n^2/30^2=216/25$.

\subsection{From the right-hand estimate to the unrestricted minimum}
For completeness we explain why only the originally blue pairs enter
the right-hand asymptotic for arbitrary competitors. Fix
$0<c<216/25$. Suppose that for a sequence $d\downarrow0$ a graphon at
$X=s+d$ has $Y<t-\lambda_R d+cd^2$. Minimize
\[
 J=Y+\lambda_R X-c(X-s)^2+d^{-1/2}(X-s-d)^2.
\]
Its minimum is strictly below $F_0=t+\lambda_Rs$. The penalty forces
$X\to s$, since the other terms are bounded. Then $Y\to t$ and the
minimizers converge to $W_S$ by \cite{ppss}. Write $D=X-s$. The
bound $Y+X\ge t+s$ gives $D>0$ eventually: for $D\le0$ small,
$(\lambda_R-1)D-cD^2\ge0$, contradicting $J<F_0$.
The localization argument applies, with limiting
$\beta\in[\lambda_R,\lambda_L]$ along a subsequence.

If the limit exceeds $\lambda_R$, only the class interiors can
change. Replacing the internal blue kernels by regular triangle-free
kernels at fixed means decreases $Y+\lambda_R X-cD^2$, by the
same comparison used on the left, now with
$\lambda'=\lambda_R-c(X(W)+X(W')-2s)=\lambda_R+o(1)$.
For the resulting finite graphons the objective is at least $F_0$
locally. Indeed the coefficient of $\sum m_i$ is strictly positive
because $\lambda_R<\lambda_L$, the mass quadratic form is positive
definite on the zero-sum subspace (the matrix $A$ in the right-hand
calculation), and $D=O(\|v\|^2+\sum m_i)$. The cross terms
$O(\|v\|\sum m_i+(\sum m_i)^2+\|v\|^3)$ are absorbed by this
positive linear and quadratic bound. This contradicts $J<F_0$.

It remains that $\beta\to\lambda_R$. Now every originally red block,
including the diagonals, is fixed. Since $F-F_0<cD^2$, coercivity in
\eqref{eq:right-kernel-bound} gives $\|v\|^2+S^2+V=O(D^2)$.
Equation \eqref{eq:right-x} gives $S=(27^3/30)D+O(D^2)$.
Substituting this in \eqref{eq:right-kernel-bound} contradicts
$c<216/25$. Letting $c\uparrow216/25$ and using the single-pair
upper construction proves the expansion on the right through quadratic order.

\section{Selection on the right}\label{sec:cubic}
We give the additional argument that selects a single originally blue
pair. This requires the cubic terms: the quadratic form computed above
admits many minimizing directions in the nonnegative cone.
Write $\lambda=\lambda_R-h$ with $h>0$ small. Globally minimize
$Y+\lambda X$ on $s\le X\le s+\sqrt h$. The single-pair construction
beats the value at $s$ for a suitable $X-s$ of order $h$. The far
endpoint is excluded by the quadratic asymptotic just proved. Thus all minimizers
are interior to the cap and the first variations of the linear
objective are unrestricted. As $h\downarrow0$ they converge to
$W_S$ by the stability argument above. In the localization the
multiplier is now exactly $\lambda_R-h$, so the red interclass pairs
and red interiors stay fixed. The normalized opened degrees
$D_i(z)$ tend uniformly to zero outside null sets.

Use the notation of \eqref{eq:right-kernel-bound}.
The uniform expansion of $f(s+D)$ in the quadratic asymptotic just proved and
the single-pair upper construction imply
\[
 D=X-s=\frac{25}{432}h+o(h).
\]
Indeed, first complete the square with any lower quadratic
coefficient smaller than $216/25$ to get $D=O(h)$. Then divide by
$h^2$ and minimize the limiting quadratic in $D/h$. The two estimates
\eqref{eq:right-kernel-bound} and \eqref{eq:right-x} now give
\[
 S=\frac{1215}{32}h+o(h),\qquad
 \|v\|=O(S),\qquad V=O(S^2).
\]
In particular $nh/S\to32/45$. Also every limit of $m/S$ is supported
on cells no two of which are opposite edges of an old blue $K_4$:
the sharp quadratic asymptotic forces $m^{\mathsf T}Tm=o(S^2)$.

Two uniform estimates on minimizers will be needed below. First,
\begin{equation}\label{eq:sup-row}
 \rho=\max_i\|D_i\|_\infty=O(S).
\end{equation}
To see this, use the edge derivative at an originally blue pair
$ij$, with roots $z$ and $z'$ in the two classes. Write
$a=D_i(z)$, $a'=D_j(z')$. Then
\[
 n^2(\lambda T_{zz'}-2Q_{zz'})
   =24(a+a')+O(h+\|v\|+S)
            +O(\rho+h+\|v\|)(a+a').
\]
Here are the details of the expansion. A new red degree into a class
red-adjacent to the other root has coefficient $\lambda_R n=24$
in $n^2\lambda T_{zz'}$. In a common blue class $k$ the overlap of
the two root neighbourhoods has coefficient $+24$ in the same
term. For the blue count, set
$g_k(u)=(1-U_{ik}(z,u))(1-U_{jk}(z',u))$ on each common blue
class, giving
$Q_{zz'}=\sum_{k,\ell}w_kw_\ell B_{k\ell}
\int g_k(u)g_\ell(v)(1-U_{k\ell}(u,v))\,du\,dv$
where the sum is over common blue classes. Each common class has six
blue neighbours in that common neighbourhood. At balanced weights the
linear term in $-2n^2Q_{zz'}$ is therefore $24$ times the sum of
the two red degrees less their overlap. This cancels the overlap
in the red count. The terms with deficits from both $g_k$ and
$g_\ell$ have size $O((a+a')^2)$, and all terms containing
$U_{k\ell}$ have size $O(S)$ since the other factors are bounded.
Changing the weights and multiplier gives the displayed error.
Since $a+a'\le2\rho=o(1)$, the derivative can be nonpositive on
$U_{ij}>0$ only when $a+a'=O(S)$. Almost every row with positive
degree has such a partner in at least one opened cell. This proves
\eqref{eq:sup-row}.

Second, stationarity in the 26 free class masses implies
\begin{equation}\label{eq:weight-refinement}
 v=Lm+O(S^2).
\end{equation}
Vary the masses while retaining all conditional kernels and means.
In $n^4(Y+\lambda X)$ the projected weight gradient is
$2(I-J/n)(Av+Cm)+O(S^2)$. The terms with at least two changed
edges are $O(S^2)$ also after mass differentiation: for incident
edges use \eqref{eq:sup-row}, and for disjoint edges use independence.
The weight Taylor error from the constant and linear terms is
$O((\|v\|+S)^2+h(\|v\|+S))$. Inverting $A$ on the tangent space
gives \eqref{eq:weight-refinement}. 
In the comparisons below, for mass $S$ the single-pair competitor with
optimal nearby weights satisfies $X-s=30S/n^3+O(S^2)=\Theta(h)$.
It therefore lies in the interior of the same cap.

\subsection{Selection of one pair to the right of the Schl\"afli point}
Use the notation of the right-hand quadratic calculation. Write $h=8/9-\lambda$,
$G=n^4(Y+\lambda X)$, $\rho=\max_i\|D_i\|_\infty$, and
$V=\sum_i\operatorname{Var}D_i$. In this section we use the localization and
stationarity estimates
\begin{equation}\label{eq:right-inputs}
 \rho=O(S),\qquad v=Lm+O(S^2),\qquad
 nh/S\longrightarrow 32/45 .
\end{equation}
All limits in this section concern a sequence of the localized minimizers with
$S\to0$. Write $e_*$ for a pair of maximum mean and
$M=S-m_{e_*}$. The benchmark $g_h(m)$ is the local minimum of $G$ over
class weights for the graphon with \emph{constant} cell means $m$. Its weight
vector is analytic in $(h,m)$ by positive definiteness of the restricted
weight Hessian. At $m=0$ these weights are balanced for all small $h$, by
transitivity and local uniqueness. In the coordinates $v$ its minimizer is
$v_h(m)=Lm+O(S^2+|h|S)$. Put $t_i=\mathbb E D_i=\sum_{e\ni i}m_e$.

We first give a finite coefficient calculation. Taylor-expand $g_h$ at
$(h,m)=(0,0)$, keeping terms of total degree at most three. The term in
$m$ alone of degree two is $m^{\mathsf T}(H+C^{\mathsf T}L)m$ and the
term of degree $hm$ is a multiple of $hS$. To compute degree three one
may set $v=Lm$ throughout: the difference between the two choices of
$v$ costs $O((S^2+|h|S)^2)$ by weight stationarity. Let $Q_X$ denote
the degree-two part of $n^3 X$ after this substitution. The cubic evaluated
at $nh=(32/45)S$ is a homogeneous polynomial in $m$ with coefficient
tensor $T$, constructed from the cubic term of $n^4(Y+(8/9)X)$ by
subtracting $(32/45)S Q_X$. Each ordered index of our symmetric tensor
ranges over $E$. For the actual $h$ in \eqref{eq:right-inputs}, comparisons
at fixed $S$ may use $T$ with error $o(S^2 M)$. Indeed
$Q_X(m)-Q_X(Se_{*})=O(SM)$, with $e_*$ here and below also denoting its
unit vector. The analytic terms of total degree at least four have
differences $O(S^3 M)$ by the mean value theorem, since $h=O(S)$ and
$\|m-Se_*\|_1=2M$.

For a blue template triangle $U=ijk$, set
\[
 b_{U,f}=12\sum_{\ell\in N_B(i)\cap N_B(j)\cap N_B(k)} L_{\ell f}
            +32/15,\qquad b_U=\sum_f b_{U,f}m_f .
\]
Define a symmetric tensor $P$ from $T$ by subtracting from its polynomial
$2\sum_U b_U(m_{ij}m_{ik}+m_{ij}m_{jk}+m_{ik}m_{jk})$,
and adding $24m_e m_f m_g$ for every three-edge star
whose four classes span an old blue clique. The following coefficient
facts are rational:
\begin{align*}
 P_{eee}&=c=-6433/405, &
 P_{efg}&\ge c+129/20 \quad\text{unless } e=f=g,\\
 b_{U,f}&\ge-21/5, &
 b_{U,f}&\ge0 \quad\text{when $f$ meets a class in $U$.}
\end{align*}
The finite integer verification in \texttt{verify\_right\_cubic.py} enumerates
the class multisets of sizes three and four with their multinomial
multiplicities, forms the homogeneous terms at $v=Lm$, and checks these
entrywise. The blue pairs are transitive, so one index of $P$ can be fixed.
In particular
\begin{equation}\label{eq:schcubicgap}
 P(m,m,m)-cS^3\ge(129/20)\big(S^3-\sum_e m_e^3\big).
\end{equation}
There is no assumption about the support of $m$.

Here is the comparison for general kernels. Within a triangle $U=ijk$
let $W_{i;jk}=\mathbb E[d_{ij}d_{ik}]$ be a wedge rooted at $i$.
Let $T_U$ be the kernel triangle density. Each wedge density dominates
$T_U$. Apply the lower Bonferroni bound through three changed edges to
each old blue clique; the red triangle expansion is exact. On subtracting
the same formulas for the constant means, terms with at most one change
and pairs of disjoint changes cancel identically. At balanced weights
the adjacent pairs of changes contribute $72V$ to this difference, as in
the quadratic calculation. To first order in $v,h$, assign to every
\emph{ordered} wedge $j-i-k$, including $j=k$, the common reference
coefficient
\[
 72+72(v_i+v_j+v_k)-3nh.
\]
This is the correct coefficient if $jk$ is red. If $jk$ is blue, there
are six extensions to a blue four-clique, and its extra coefficient is
$b_U+o(S)$, by \eqref{eq:right-inputs}. A red kernel triangle in $U$
has net coefficient $-2b_U+o(S)$: in ordered counting this is the
difference between $6n\lambda\prod_{r\in U}(1+v_r)$
and $24\prod_{r\in U}(1+v_r)\sum_{\ell\in N_B(U)}(1+v_\ell)$.
For $j=k$ the stated reference coefficient has error $O(S^2)$. For distinct $j,k$ joined in red the reference expression likewise agrees to first order.
The same $O(S^2)$ Taylor error holds for the reference expression on all
other wedges before replacing $nh$ by $(32/45)S$.

We spell out the errors to retain the factor $M$ even as $M/S\to0$.
At each class let $a_i$ be its total degree on pairs other than $e_*$.
Then $\mathbb E a_i\le M$ and $\mathbb E a_i^2\le\rho M$.
The dominant degree, where present, equals $D_i-a_i$.
It follows that $\sum_{ij}\operatorname{Var}(d_{ij})=O(V+SM)$.
The nonconstant first-order coefficients of the common reference wedge
give errors $O(SV+S\sqrt{V(V+SM)})$ by Cauchy--Schwarz:
after summing the change from means, the $v_i,h$ terms multiply
$\operatorname{Var}D_i$, and the $v_j,v_k$ terms multiply
$\operatorname{Cov}(D_i,d_{ij})$. These bounds are $o(1)V+o(S^2M)$
by Young's inequality. Second-order coefficient errors in wedge
\emph{differences} are $O(S^2)(V+SM)$ by covariance Cauchy--Schwarz.
Any sum of distinct-incident wedge densities is $O(SM)$ since $D_i\le\rho$
and at least one incident pair is minor. This also bounds the triangle
densities, so their $o(S)$ coefficient errors are $o(S^2M)$.
The constant-kernel triangles have net coefficient $O(S)$ and the sum of
their products is $O(S^2 M)$, hence their net contribution may be ignored.
The difference between the partial and full Bonferroni expansions
for constant kernels is $O(S^3M)$: in four distinct classes all six
changed pairs are distinct. The errors in replacing the coefficient
of a three-edge star or path by its balanced value $24$ are also
$O(S^3M)$, since each such tree contains a minor pair and has density
at most $\rho^2$ times the smallest of its edge means, by integrating
successive leaves towards that edge.

After making the two compensating changes defining $P$, it remains to bound
the general-kernel contributions from wedges and triangles, stars, and paths.
For each external direction $f$, the wedge and triangle combination within
$U$ remaining is
\[
 2m_fb_{U,f}\bigl(W_{i;jk}+W_{j;ik}+W_{k;ij}-T_U\bigr).
\]
The term is nonnegative if $b_{U,f}\ge0$. Otherwise $f$ is incident with
none of $i,j,k$ and the triangle term can be discarded. For a fixed root
$i$ the sum of its \emph{ordered} distinct-incident wedges is bounded by
\[
 \mathbb E D_i^2-\sum_{e\ni i}m_e^2
 =\operatorname{Var}D_i+\sum_{e\ne g:\ i\in e\cap g}m_em_g .
\]
Therefore the total loss is at most $(21/5)$ times the mass of ordered
triples $(f,e,g)$ with $e\ne g$ meeting at a vertex $i$ outside $f$,
plus $O(SV)$. Here the mass of a triple is $m_fm_em_g$.

For rooted three-edge stars, summing over every unordered triple of
distinct leaves with coefficient $24$ costs at most
\[
 4\sum_i\biggl(\mathbb E D_i^3-
                   \sum_{e\ni i}\mathbb E d_{ie}^3\biggr)
 \le 4\sum_i\biggl(t_i^3-\sum_{e\ni i}m_e^3\biggr)+O(\rho V).
\]
Here $d_{ie}$ denotes the degree on the indicated pair, and
$\mathbb E D_i^3=t_i^3+O(\rho\operatorname{Var}D_i)$.
This charges only nondiagonal triples all of whose edges share a vertex.
Such a common vertex is unique, and these triples are disjoint from the
previous wedge charges. The combined wedge, triangle and star loss is
thus bounded by $(21/5)(S^3-\sum m_e^3)+o(1)V$.

The only other negative triple terms in the lower Bonferroni bound are
three-edge paths in blue cliques. We can drop the corresponding positive
term arising from subtraction of the constant-mean path count. To make
the comparison explicit, let $O(m)=24\sum_{\{e,f\}\,\mathrm{opposite}}m_em_f$,
the nonnegative part of the reduced quadratic form. The preceding estimates,
and $G(v,m)\ge g_h(m)$ for the constant-mean graphon, imply for the original
graphon
\begin{align}
 G-G_{\rm bench}\ \ge\ 
 &O(m)+(129/20-21/5)(S^3-\sum_e m_e^3)+(72-o(1))V\notag\\
 &\hspace{22mm}{}-24\sum_{P}\tau(P)-o(S^2M),
 \qquad G_{\rm bench}=g_h(Se_*).
 \label{eq:right-path-margin}
\end{align}
Here the sum includes every unoriented path on the four classes of each
old blue four-clique, and $\tau(P)$ is its red kernel density.

First we show $M=o(S)$. From the quadratic analysis, every subsequential
limit of $m/S$ for our minimizers is supported on a set containing no
opposite pair in an old blue clique. This follows also by comparison with
$g_h(Se_*)$: its scaled quadratic has the same term $(32/3)S^2$, the term
$O(m)$ vanishes at that benchmark, and the general-kernel error after the
quadratic bound is $o(S^2)+o(1)V$. Consider such a subsequence. Every
path $P$ in \eqref{eq:right-path-margin} contains two opposite terminal
edges, so at least one edge has mean $o(S)$. Integrating towards that
edge gives $\tau(P)\le\rho^2\min_{e\in P}m_e=o(S^3)$. If $M$ fails
to be $o(S)$ on this subsequence, $S^3-\sum m_e^3$ is bounded below
by a positive constant times $S^3$. Equation \eqref{eq:right-path-margin}
then contradicts minimality against the benchmark.

It remains to establish that $M=0$. Suppose $M>0$ and $M=o(S)$,
and write $e_*=ij$. Paths with terminal edge $e_*$ and opposite edge $f$
have total cost $O(\rho^2m_f)$ for each $f$. Since $m_{e_*}\sim S$
and there are finitely many paths, these are absorbed by the summands
$24m_{e_*}m_f$ in $O(m)$. Paths all of whose edges are minor have at
least one of their two internal classes, say $k$, outside $\{i,j\}$.
Let $f$ be the middle edge. Integrating off the two terminal classes yields
\[
 \tau(P)\le \rho\,\mathbb E[D_k d_{kf}]
 \le \rho\big(t_km_f+\sqrt{V\rho m_f}\big).
\]
Here $t_k\le M$, so this is $o(S^2M)+o(1)V$.
For the paths with middle edge $e_*$, summing all possible ordered
choices of the two terminal classes gives an upper bound
\[
 \int U_{ij}(z,z')a_i(z)a_j(z')\,dz\,dz'
 \le \tfrac12\big(\mathbb E[d_{i,e_*}a_i^2]
                    +\mathbb E[d_{j,e_*}a_j^2]\big).
\]
For each endpoint $k$ one has $d_{k,e_*}=D_k-a_k$, so
$(D_k-a_k)a_k^2\le D_k^2a_k/4$. Moreover
\[
 \mathbb E[D_k^2a_k]\le
 t_k^2\mathbb E a_k+O(\rho\sqrt{V\rho M})
 \le S^2\mathbb E a_k+o(S^2M)+o(1)V .
\]
A minor edge meets at most one endpoint of $e_*$, whence
$\mathbb E a_i+\mathbb E a_j\le M$. Thus the cost including the factor
$24$ of all remaining paths is at most $3S^2M+o(S^2M)+o(1)V$.
Since $S^3-\sum_e m_e^3=(3+o(1))S^2M$, the positive coefficient
of $S^2M$ left in \eqref{eq:right-path-margin} is
\[
 3(129/20-21/5)-3=15/4>0 .
\]
This again contradicts minimality against $g_h(Se_*)$ and proves $M=0$.

For a single changed pair there is no old blue clique subject to more
than one change. The only nonconstant-kernel contributions are the
nonnegative degree variances from red triangles with two vertices in
one of its endpoint classes and one in the other. Their coefficients
are strictly positive. Thus the minimizing value is attained by the
constant kernel, and the problem reduces exactly to optimizing the class
weights and the one mean. The positive weight Hessian and the remaining
Schur complement $32/3$ give a positive definite Hessian on this face at
$h=0$. The implicit function theorem supplies its unique analytic
stationary branch locally, up to automorphisms carrying the active
pair to different blue pairs.

For each small $h>0$ the constrained-slab minimizer constructed above
lies on this branch, so its triangle increment is
$D(h)=(25/432)h+o(h)$. The stationary weights and the mean are analytic
in $h$, hence $D'(0)=25/432>0$. Analytic inversion now realizes every
sufficiently small positive $D$. Any other minimizer of $Y$ at
$X=s+D(h)$ attains the same slab objective and is subject to the
same single-pair argument. The variance equality is exactly biregularity
on that pair. This proves the assertion about every minimizer in
Theorem~\ref{thm:right-exact}.

\subsection{Polynomial formula to the right of the Schl\"afli point}

Fix the opened pair. Its setwise stabilizer has four orbits on the classes: the two endpoints, the five common red neighbors, the ten vertices blue to exactly one endpoint, and the ten common blue neighbors. Write $a,b,c,d$ for the respective per-class weights, so $2a+5b+10c+10d=1$. The uniqueness of the stationary weights forces one weight on each orbit. The orbit assertions can be verified without a group identification: under the generators given in the left-hand matrix calculation, the orbits of a marked blue pair together with a marked vertex have sizes $216\cdot 2,216\cdot5,216\cdot10,216\cdot10$.

Write $p$ for the red density on the opened pair. The two density polynomials are
\begin{align*}
 X&=X_0+30a^2b p+6a^3p^2, & Y&=Y_0-720a^2d^2p,\\
 X_0&=2a^3+30a^2(b+c)+30a(b+c)^2+5b^3+30b^2(c+3d)\\
    &\qquad +30bc^2+180bd^2+130c^3+240c^2d+120cd^2+100d^3,\\
 Y_0&=720a^2d^2+480a(c^3+3c^2d+6cd^2+3d^3)
       +120b^4+960b^3c\\
    &\qquad+720b^2(3c^2+2cd)+480b(2c^3+9c^2d+6cd^2+d^3)\\
    &\qquad+240c^4+480c^3d+2880c^2d^2+1920cd^3+120d^4 .
\end{align*}
Indeed, a red triangle with just one opened edge uses a common red neighbor; with two such edges its remaining vertices belong to a single endpoint class. Each affected blue four-clique has exactly two vertices in the common blue neighborhood, which spans thirty edges. Counting ordered triples and quadruples in the original weighted template gives $X_0,Y_0$.

For a prescribed density $x=s+\delta$ in the proven interval, put
\[
 \ell=-Y_p/X_p=\frac{120d^2}{5b+2ap}.
\]
Solve $X=s+\delta$ and $2a+5b+10c+10d=1$ together with
\[
 \frac{Y_a+\ell X_a}{2}=\frac{Y_b+\ell X_b}{5}
 =\frac{Y_c+\ell X_c}{10}=\frac{Y_d+\ell X_d}{10}
\]
for the solution near $(a,b,c,d,p)=(1/27,1/27,1/27,1/27,0)$. The exact minimum equals $Y$ at that solution. These equations are the constrained stationary equations for the one-pair face, and the positive Hessian proved above gives local uniqueness. Equivalently eliminate $d$ from the normalization and $p$ by the small root of the quadratic equation for $X$ and set the remaining three partial derivatives of $Y$ to zero.

The class weights and mean on this branch satisfy
\[
 p=\tfrac{6561}{10}\delta+O(\delta^2),\qquad
 (a,b,c,d)=\tfrac1{27}(1,1,1,1)+\tfrac9{80}\delta(-55,-28,-1,26)+O(\delta^2).
\]
The first-order weight coefficient follows from the corresponding column of $L$, whose four entries are $(-55,-28,-1,26)/216$. The cubic coefficient computed for $v=pL_e$ is the actual cubic coefficient on the branch: the optimizing weights differ from these by $O(p^2)$; the weighted objective at $\lambda=8/9$ differs by $O(p^4)$, and the triangle densities differ by $O(p^3)$ since the projected weight derivative of $X$ vanishes at the origin. Thus the value at the prescribed density is
\[
 f(s+\delta)=t-\frac89\delta+\frac{216}{25}\delta^2-
              \frac{42206913}{5000}\delta^3+O(\delta^4).
\]

The kernel on the opened pair can be any bipartite graphon of constant degree $p$ on each side. The new two-edge terms in $X$ only use its degree second moments, and $Y$ only uses its mean. Thus there are continuum many distinct extremizers on the right as well: for example, split each side of the opened pair into two equal classes and use $p+z$ on the two diagonal cross pairs and $p-z$ on the other two. For $0\le z\le\min(p,1-p)$ the bipartite four-cycle density is $p^4+z^4$. In the total red four-cycle density, alternating visits to the two endpoint classes give $2a^4$ times this expression. Every other term uses a forest in the varying kernel and depends only on $p$.

\paragraph{A realizability cutoff.}
The same positive-weight solution of the four-orbit stationarity equations continues analytically with strictly increasing $X$ on the entire feasible parameter range $0\le p\le1$. Its final density lies in
\[
 0.05769108<X(1)<0.05769109.
\]
This bounds the length of the initial construction branch; global optimality could end sooner. The script \texttt{verify\_right\_endpoint.py} checks the orbits and density formulas and certifies the endpoint. It uses the same contraction argument as for the left construction. With $(k,l,r)=(b/a,c/a,d/a)$ the common denominator of the three weight equations is $5k+2p$. After clearing this denominator, the equations are polynomials; the normalized triangle density is $X(1,k,l,r,p)/(2+5k+10l+10r)^3$. The checker certifies the stationary ratios in $150$ overlapping contractions on successive intervals of width $1/150$ and encloses the derivative of the triangle density above zero there. At $p=1$ it refines the ratio enclosure to a box of radius $10^{-10}$ to obtain the displayed bound.

\section{The slope before the zero interval}\label{sec:zero}

Write $X=t(K_3,W)$, $Y=t(K_4,1-W)$, $A=1/9$, $r=\sqrt2-1$, $q=1-r$, $\lambda=8r/3$, and $f(x)=\min_{X=x}Y$. Red denotes $W$. The following bounds give the endpoint derivative and an interval for its second-order behavior:
\[
 -5.159\ <\ \liminf_{d\downarrow0}\frac{f(A-d)-\lambda d}{d^2}\ \le\ \limsup_{d\downarrow0}\frac{f(A-d)-\lambda d}{d^2}\ \le\ -\frac{23}{16}-\frac{5\sqrt2}{2}.
\]
In particular $f(1/9-h)=\lambda h+O(h^2)$ and its left derivative
at the threshold equals $-\lambda$. The exact algebraic lower bound below is $-5.1581487\ldots$ and the upper bound is $-4.9730339\ldots$. The exact second-order coefficient remains undetermined.

\paragraph{Endpoint localization.} We use the theorem of Das, Huang, Ma, Naves and Sudakov and Pikhurko--Vaughan \cite{das,pv} that $Y=0$ implies $X\ge A$, with equality precisely for three balanced red cliques. Let $y_*=Y(W_*)\to0$ with $X(W_*)+Y(W_*)/\lambda<A$ and let $M=y_*^{-1/2}$. Minimize
\[
 J=X+Y/\lambda+M(Y-y_*)^2.
\]
Write $W$ for a minimizing graphon and $b=1/\lambda+2M(Y-y_*)\ge1/\lambda-o(1)$. Graphon compactness and endpoint uniqueness show $Y\to0$, $X\to A$, $M(Y-y_*)^2=o(1)$ and $bY=o(1)$. Graphon cut convergence to the zero--one three-clique graphon implies $L^1$ convergence after relabeling, since on each block the error has one sign. Using the three balanced reference classes, write $p_i(z)$ for the mean red adjacency of $z$ to class $i$. Perturbing the underlying measure by density $1+\epsilon g$ with $\int g=0$ gives $3T_z+4bQ_z=3X+4bY=1/3+o(1)$ a.e., with $T_z,Q_z$ the two rooted densities. Replacing only edges away from the root by the reference block values gives uniform error $o(1)$ for $T_z,Q_z$ by telescoping. Since $b\ge1/\lambda-o(1)$ and $Q_z\ge0$, we obtain
\[
 \sum_i p_i(z)^2+r^{-1}\prod_i(1-p_i(z))\le1+o(1).
\]
The left side has minimum 1 on the cube, attained at the three unit vectors and at $(r,r,r)$. In the interior its stationary equations imply $p_i(1-p_i)$ is constant, hence either all coordinates agree or they take two complementary values. The all-equal stationary value occurs at $r$. A mixed stationary vector has two entries $1-2r$ and one entry $2r$, and its excess above 1 is $(1-2r)^2>0$. On a face $p_i=1$ the assertion is immediate. On a face $p_i=0$ the Hessian in the other two coordinates is indefinite since $1/r>2$, and on edges the minimum is at a unit vector.

Consequently the unit interval has three classes $A_i$ corresponding to the unit vectors and an exception class $E$ corresponding to $(r,r,r)$, with uniform $o(1)$ profile errors outside null sets by compactness. Their measures are $a_i=1/3+o(1)$ and $e=o(1)$, since $L^1$ convergence guarantees the original and new normal classes have small symmetric differences. The first edge derivative is $3T_{zw}-6bQ_{zw}$, where $T_{zw}$ is the red codegree and $Q_{zw}$ the blue-edge density inside the common blue neighborhood, counting ordered pairs. It is nonnegative wherever $W<1$ and nonpositive wherever $W>0$. For $z,w\in A_i$, the two densities are $1/3+o(1)$ and $2/9+o(1)$, uniformly. Since $1/\lambda>3/4$, this forces all $A_i$ to induce red cliques. In particular $e>0$, since otherwise $X\ge\sum_i a_i^3\ge A$, contradicting $J<A$. All cross red degrees between large classes are $o(1)$ uniformly. For $z\in E$, the mean red degree into each $A_i$ is $r+o(1)$ uniformly. In particular $Y=(y_1+o(1))e$, where $y_1=24q^3/27$, since the blue four-cliques consist to first order of one exception and one vertex per normal class.

\paragraph{A lower estimate.} Put $F=Y+\lambda X$ and write $u_i=a_i-(1-e)/3$. On $E$, let $p_i(z)$ denote its conditional red degree into the actual $A_i$. For $x\in A_i$, put $p(x)=\EE_{z\in E}(1-W(z,x))$ and $d_j(x)=\int_{A_j} W(x,y)\,dy$ for $j\ne i$. Momentarily pretend all $E$ pairs are red. The unaltered normal cliques contribute $\lambda\sum a_i^3$. Terms containing one exception, without the normal cross edges, give
\[
 e\EE_z\bigg[3\lambda\sum_i a_i^2p_i(z)^2+24a_1a_2a_3\prod_i(1-p_i(z))\bigg].
\]
The bracket has a stationary point at $p_i=r$ when $a_i=1/3$ and a positive definite Hessian there (diagonal $2\lambda/3$, off-diagonal $8q/9$). Thus uniformly on the allowed neighborhood its infimum is bounded below by its value at $(r,r,r)$ minus $O((e+\|u\|)^2)$ by completing the square in the Taylor expansion.

For each normal cross pair $(x,y)\in A_i\times A_j$, set $v_{xy}=\EE_{z\in E}W(z,x)W(z,y)$ and $u_{xy}=\EE_{z\in E}(1-W(z,x))(1-W(z,y))=p(x)+p(y)-1+v_{xy}$. An old cross edge creates red triangles involving an exception at cost $6\lambda e v_{xy}W(x,y)$. In the one-exception blue four-clique density, using the union bound on the three normal cross edges bounds the loss from this pair by $24e a_k(q+o(1))u_{xy}W(x,y)$, with a uniform upper approximation $q+o(1)$ for blue row degrees into $A_k$. Since $6\lambda>8q$, discard the nonnegative coefficient of $v_{xy}$. Counting red triangles on two normal classes with the single vertex $x\in A_i$ gives $3\lambda\int_{A_i}d_j(x)^2\,dx$. Red triangles spanning three normal classes have a nonnegative contribution. For each orientation $i\to j$, completion of the square now bounds the total by at least
\[
 -\frac{48}{\lambda} e^2 a_k^2(q+o(1))^2\int_{A_i}(p(x)-1/2)_+^2\,dx.
\]
The two-exception red triangles, provisionally counting $E$ as red, give $3\lambda e^2\sum_i\int_{A_i}(1-p(x))^2\,dx$. Summing the oriented bounds and using $32q^2/(9\lambda^2)=1$ gives at least
\[
 3\lambda e^2\sum_i\int_{A_i}\big[(1-p(x))^2-(p(x)-1/2)_+^2\big]dx-o(e^2)
 \ \ge\ 3\lambda e^2(3/4-q)-o(e^2).
\]
Here $(1-p)^2-(p-1/2)_+^2\ge3/4-p$ and the mean blue attachment approaches $q$.

For actual pairs $z,w\in E$, let $h_i$ be the mean of $W(z,x)W(w,x)$ on $A_i$, so $0\le h_i\le r+o(1)$. Changing an $E$ pair from red to blue changes the contribution from configurations with exactly two exceptions by $4e^2/3$ times
\[
 L(h)=\sum_{i<j}(1-2r+h_i)(1-2r+h_j)-2r\sum_i h_i,
\]
up to uniform $o(e^2)$ in the integrated densities. Indeed the removed red triangles carry coefficient $3\lambda e^2\sum_i a_i h_i$ and new blue four-cliques carry coefficient $12e^2\sum_{i<j}a_i a_j(1-2r+h_i)(1-2r+h_j)$. The normal cross edges cause $o(e^2)$ global error, by their vanishing density. Thus the correction is bounded below by $(4/3)e^2\min_{[0,r]^3}(L\wedge0)-o(e^2)$. Multiaffinity gives the four corner values, in order of increasing number of coordinates equal to $r$,
\[
 51-36\sqrt2,\quad c_1=31-22\sqrt2,\quad c_2=14-10\sqrt2,\quad 0.
\]
The smallest is $c_2$. Configurations with at least three exceptions contribute $O(e^3)$.

Combining the estimates gives
\[
 F\ge \lambda A + (B+4c_2/3-o(1))e^2,
 \qquad B=(82-58\sqrt2)/9.
\]
Indeed $\sum a_i^3=(1-e)^3/9+(1-e)\sum u_i^2+\sum u_i^3$, and the linear term in $u$ of the symmetric bracket at $(r,r,r)$ vanishes on $\sum u_i=0$. The positive $\sum u_i^2$ term absorbs the $O(e\|u\|^2)$ errors. The remaining expression before the $E$-pair correction is
\[
 \lambda(1-e)^3/9+e\big[\lambda(1-e)^2r^2+(8/9)(1-e)^3q^3\big]+3\lambda e^2(3/4-q)-o(e^2).
\]
Its linear coefficient vanishes and its quadratic coefficient is $B$.

To transfer the localized bound, any sequence hypothetically violating the asserted lower estimate has $X(W_*)=A-d$, $y_*=Y(W_*)<\lambda d$, and $J(W_*)<A$. Compactness ensures $y_*>0$ for $d>0$. With $C=(B+4c_2/3)/(\lambda y_1^2)$, our penalized minimizer satisfies $J(W)\ge A+(C-o(1))Y^2+M(Y-y_*)^2$. Minimizing the right side over $Y\in\mathbb R$ gives $J(W_*)\ge A+(C-o(1))y_*^2$, since $M\to\infty$. Consequently $y_*=\lambda d+O(d^2)$ under the violation assumption, and its second-order coefficient is bounded below by $(B+4c_2/3)/(1/3-r^2)^2$, using $y_1=\lambda(1/3-r^2)$. This equals $-(11+13\sqrt2)/4$.

\paragraph{A tighter lower constant.} One can improve the lower constant to approximately $-5.15815$ by keeping column information from the preceding estimate. Write $d_i(x)=1-p(x)$ on $A_i$, and use the exact identity
\[
 (1-p)^2-(p-1/2)_+^2=3/4-p+(d_i-1/2)_+^2.
\]
The extra energy, in units of $e^2$, is $\lambda\sum_i\EE_{x\in A_i}(d_i-1/2)_+^2+(4/3)\EE_{z,w}(L(h)\wedge0)$, up to $o(1)$. Write $v_i=h_i/r$, $U=c_2-2c_1>0$, $V=3(c_1-c_2)>0$ and $g(t)=3c_1t+3Ut^2+Vt^3$. The function $L\wedge0$ is concave separately in each variable, so interpolating its corner values gives
\[
 L(h)\wedge0\ge c_1\sum v_i+U\sum_{i<j}v_iv_j+Vv_1v_2v_3-o(1).
\]
The negligible error allows the row measures $r+o(1)$ to vary. Each kernel $v_i-r$ is, up to a uniform $o(1)$ error, the Gram kernel $r^{-1}\langle W(z,\cdot)-r,W(w,\cdot)-r\rangle$ on conditional $A_i$. The integral of a product of distinct such Gram kernels is nonnegative, being a squared tensor norm. Expanding about $v_i=r$ and retaining the constant and linear terms gives
\[
 \EE(L\wedge0)\ge g(r)+k\sum_i(\EE d_i^2/r-r)-o(1),\qquad k=c_1+2Ur+Vr^2<0.
\]
Set $l=4k/(3r)$ and $t=(2\sqrt{1+l/\lambda})^{-1}$. On $0\le s\le1$ we have $ls^2+\lambda(s-1/2)_+^2\ge s[lt+\lambda(t-1/2)^2/t]$, by minimizing the ratio of the left side to $s$. Since $\EE d_i=r+o(1)$, the previous lower-bound proof holds with $4c_2/3$ replaced by
\[
 K=4g(r)/3-4kr+3r[lt+\lambda(t-1/2)^2/t].
\]
Consequently the normalized liminf is at least $(B+K)/(1/3-r^2)^2=-5.1581487\ldots$.

\paragraph{A construction.} Split off a class $E$ of measure $e$, with its members uniformly labeled by three independent signs. Each of the three equal red cliques of measure $(1-e)/3$ consists of two sign sets of conditional measure $r$ each and an unused set of measure $d_0=1-2r$. For an exception $z$, make its red neighbors in $A_i$ the sign set with sign $z_i$. Color a pair in $E$ blue when the sign vectors agree in one or two coordinates, and red otherwise. Between normal cliques use red edges only on pairs of unused vertices, with common probability $\gamma_e=2eq/(\lambda d_0)$ for sufficiently small $e$. The resulting conditional red degree to the other normal clique is $a_j d_0\gamma_e$ on each unused set and zero elsewhere. At leading order it realizes the square minima $4ea_kq(p-1/2)_+/\lambda$ in every orientation. All nonzero normal cross edges have $v_{xy}=0$. The one-exception union bound has error $O(e^3)$, since all normal cross probabilities are $O(e)$. All column values $p(x)$ are $1/2$ or $1$, giving equality in the column estimate. All other terms in the lower-bound argument agree through quadratic order except the $E$-pair energy, whose mean is $3(c_1+c_2)/8$ because the number of equal coordinates is binomial $(3,1/2)$. Therefore
\[
 A-X=(1/3-r^2)e+O(e^2),\qquad F-\lambda A=\big[B+(c_1+c_2)/2\big]e^2+O(e^3).
\]
The construction gives a polynomial path and its triangle deficit has nonzero derivative, so it realizes all sufficiently small positive deficits. Division by $(1/3-r^2)^2$ proves the stated upper coefficient.

\section{A certified comparison at \texorpdfstring{$x=1/36$}{x=1/36}}\label{sec:interior}
An exact answer is still missing at the point $x=1/36$ between the
pentagon and the Schl\"afli graph. The following two bounds apply:
\[
 \frac{9779111203}{120000000000}\le f(1/36)\le U,
\quad U=0.08332224180730947\ldots .
\]
Numerically this gives $0.08149259<f(1/36)<0.08332225$.

For the lower bound, use Razborov's flag-algebra averaging
\cite{razborov}, as in the multiplicity certificates of \cite{ppss}.
For $k\in\{0,2,4\}$ specify a labelled root type on $k$ vertices.
Given the root positions and their sampled edges, let $v$ be the
vector of conditional probabilities of all extensions by $(6-k)/2$
further vertices. Extension vertices are unlabelled and the roots
keep their order. For each type the accompanying file gives an integer
matrix $B$ and a common integer denominator $D$. Multiply
$\|B^{\mathsf T}v\|^2/D^2$ by the indicator that the roots realize
that labelled type, and take expectations. The expectation is nonnegative. Its expansion is a linear combination
of induced six-vertex host densities. To obtain them, take two
independent sets of extension vertices conditional on the roots.
The independent samples share only their roots. Averaging over all
$6!$ orderings of each host yields the coefficients used in the checker.
Only one labelled representative per root isomorphism type is needed,
since each resulting square is separately nonnegative.

Subtract these averaged squares from $Y+(6/5)X$. The smallest residual
host coefficient over all 156 unlabelled six-vertex graphs gives
\[
 Y+\frac65 X\ge\frac{13779111203}{120000000000}.
\]
Specializing to $X=1/36$ gives the stated lower bound. For the upper
bound take the rational matrix on 24 equal classes in
\texttt{one\_thirty\_sixth/certificate.json}. Modify the entry for
one pair and its transpose. The two endpoint classes have zero red
diagonals, so $X$ is affine in this entry. Solving that linear
equation gives an exactly feasible rational matrix. Counting ordered
quadruples, including repetitions of a class index, gives the upper
value $U$. Its exact numerator and denominator are printed by the
verifier and recorded in the certificate file. The verifier performs both calculations
using exact integer and rational arithmetic.

\appendix\section{The pentagon construction and its optimality}\label{ap:pentagon}

Let $W$ be a graphon. We call $W$ red and $1-W$ blue. Define
\[
 X(W)=t(K_3,W),\qquad Y(W)=t(K_4,1-W),\qquad
 f(x)=\min\{Y(W):X(W)=x\}.
\]
At $x=0$, the unique extremal graphon is the balanced blow-up of the red
pentagon, with $Y=3/25$ \cite{das,pv,pst}. Parczyk, Pokutta, Spiegel and
Szab\'o obtain the interior value $f(41/729)=320/6561$ from the
Schl\"afli graph and study other constructions \cite{ppss}. We determine
the lower boundary on an interval adjoining the pentagon.

\begin{theorem}\label{thm}
For $0<x\le 10^{-100}$ the following formula holds. The same formula holds throughout the branch near zero constructed below.
Put $C=1-2A-2B$, $q=1-x/(12A^2B)$, and define
\begin{equation}\label{eq:g}
 G_x(A,B)=2(A+C)^4-C^4+16B^4
       +8AB(A^2+B^2)q^3+12A^2B^2q^4.
\end{equation}
Let $(A(x),B(x))$ be the unique solution near $(1/5,1/5)$ of
\[
 \frac{\partial G_x}{\partial A}=0,\qquad
 \frac{\partial G_x}{\partial B}=0
\]
that tends to $(1/5,1/5)$ at zero. Then $f(x)=G_x(A(x),B(x))$.
Up to weak isomorphism, the unique minimizing graphon has part sizes
$(A,B,B,A,C)$ and matrix
\begin{equation}\label{eq:w}
 \begin{pmatrix}
 0&p&1&1&0\\
 p&0&0&1&1\\
 1&0&0&p&1\\
 1&1&p&0&0\\
 0&1&1&0&0
 \end{pmatrix},\qquad p=1-q=\frac{x}{12A^2B}.
\end{equation}
\end{theorem}

\begin{figure}[htbp]
\centering\includegraphics[width=.95\linewidth]{figures/pentagon_matching.png}
\caption{The five classes in Theorem~\ref{thm}. Drawn in red cycle order
on the left, they have labels $0,2,4,1,3$. The two dashed chords have no
common endpoint. On the right the matrix uses the original order
$0,1,2,3,4$, with widths shown equally for legibility. The actual row and
column widths are $(A,B,B,A,C)$.}
\label{fig:pentagon}
\end{figure}

The partial derivatives include the dependence of $C$ and $q$ on $A,B$,
with $x$ held fixed. Clearing their denominators gives polynomial
equations over $\mathbb Q[x]$. In particular the answer at any sufficiently
small rational $x>0$ is a specified real algebraic number. The quantitative localization in Appendix~\ref{ap:explicit} gives the explicit range $0<x\le10^{-100}$.

For \eqref{eq:w}, each red triangle uses one of the two pairs with
value $p$. The third vertex lies in a specified part of size $A$.
This gives $X=12A^2Bp$. Every blue four-clique lies in a single part
or in two cyclically consecutive parts. Counting it gives \eqref{eq:g}.
The rest of the proof establishes optimality over all graphons.

We first optimize part sizes and constant probabilities, including a
small correction that vanishes on a matching. We then localize
arbitrary competitors using the uniqueness of the extremal graphon at
$x=0$. A variance estimate on each of the five remaining bipartite
graphons gives exactly the correction covered by the finite optimization.

\subsection{The five part sizes and five chord densities}

Number the parts cyclically modulo five so that $i,i+1$ is a blue chord of the original construction. Write $w_i$ for the part sizes, $m_i$ for the constant red density on this chord, and $v_i=5w_i-1$, so $\sum_i v_i=0$. Edges between parts at cyclic distance two are red, and each part is blue. The two densities are
\begin{align*}
 x(w,m)&=6\sum_i\big[w_iw_{i+1}w_{i+3}m_i+w_{i-1}w_iw_{i+1}m_{i-1}m_i\big],\\
 y(w,m)&=\sum_i w_i^4+4\sum_i (w_i^3w_{i+1}+w_iw_{i+1}^3)(1-m_i)^3
            +6\sum_i w_i^2w_{i+1}^2(1-m_i)^4.
\end{align*}
Indeed, a red triangle meets three parts and uses one or two chords. A blue $K_4$ has support either in one part or in the two parts of a chord.

On these finite parameters write $F_h=y(w,m)+(8/5-h)x(w,m)$. The following local statement allows for the error incurred in replacing the original chord graphons by constants. In a sufficiently small fixed closed neighborhood of $(v,m)=(0,0)$, with $m_i\geq0$, the minimum of
\[
 F_h-\epsilon\sum_i m_im_{i+1}
\]
for $h>0$ sufficiently small and $0\leq\epsilon=o(1)$ is the value of $F_h$ at a single analytic branch, up to the symmetries of the cycle. Exactly two disjoint chords have positive density on this branch. In fact the argument also allows all sufficiently small fixed $\epsilon\geq0$.

To see this, subtract the value $3/25$ at the origin and multiply by $625$. Direct expansion gives the linear term $-30h\sum_i m_i$ and quadratic term at $h=\epsilon=0$
\begin{align*}
 Q(v,m)={}&42\sum_i v_i^2+48\sum_i v_i v_{i+1}
  +48\sum_i (v_{i+3}-v_i-v_{i+1})m_i\\
 &\quad+60\sum_i m_i^2+48\sum_i m_i m_{i+1}.
\end{align*}
The remainder, apart from the exact term $-625\epsilon\sum_i m_i m_{i+1}$, is $O((\lVert v\rVert+\lVert m\rVert)^3+h(\lVert v\rVert+\lVert m\rVert)^2)$. The quadratic form in $v$ alone has circulant matrix $A$ with diagonal $42$ and neighbor entries $24$. Its least eigenvalue is $42+48\cos(4\pi/5)>0$. Completing the square on $\sum v_i=0$ gives
\[
 Q(v,m)=(v-Lm)^{\mathsf T}A(v-Lm)+m^{\mathsf T}Rm,
\]
where column $i$ of $L$ has entries $(0,0,4/5,-8/5,4/5)$ in positions $i,i+1,\ldots,i+4$, and $R$ is the symmetric circulant matrix with first row $(108/5,24,96/5,96/5,24)$. These entries follow by substitution in $Q$.

On the simplex $m_i\geq0$, $\sum m_i=1$, every minimizer of $m^{\mathsf T}Rm$ has support on a matching. Indeed, if both $m_i$ and $m_{i+1}$ are positive, transferring mass between them produces a strictly concave quadratic, since $R_{i,i+1}=24>108/5=R_{ii}$. On a one-edge matching the value is $108/5$. On a two-edge matching it is minimized uniquely by putting half the mass on each edge, giving $102/5$. Thus $m^{\mathsf T}Rm\geq (102/5)(\sum m_i)^2$. This also proves coercivity of $Q$ on the cone $m\geq0$: it dominates a positive constant times $\lVert v\rVert^2+\lVert m\rVert^2$. For fixed sufficiently small $\epsilon$, subtracting $625\epsilon\sum m_i m_{i+1}$ merely replaces $24$ by $24-625\epsilon/2>108/5$ in the transfer argument. The minimum on every matching remains the same.

Choose the closed neighborhood small enough to absorb the cubic remainder into the coercivity bound. Comparison with the value at the origin shows that every minimizer satisfies $\lVert v\rVert+\lVert m\rVert=O(h)$ and is interior to the chosen neighborhood. Rescale by $h$. Along any subsequence with $\epsilon\to\epsilon_*$, the rescaled minimizers have accumulation points minimizing
\[
 Q(v,m)-625\epsilon_*\sum_i m_i m_{i+1}-30\sum_i m_i
\]
on the entire cone, by comparison with any fixed rescaled competitor. The preceding simplex argument shows that every such limit has $v=Lm$, total mass $25/34$, and mass $25/68$ on each of two disjoint chords. Pass to a subsequence and rotate or reflect the indices so the two limiting positive entries are $m_0$ and $m_2$.

The other three coordinates vanish \emph{exactly} at the minimizer for all sufficiently small $h$. At the rescaled limit, the two active coordinates of $Rm$ equal $(102/5)\sum m_i$. Each inactive coordinate of $Rm$ is at least $(108/5)\sum m_i$, since it is adjacent to at least one active chord. The corresponding partial derivative of the rescaled limiting objective is therefore strictly positive, whereas the active derivatives vanish. This gap persists for all sufficiently small $\epsilon_*$ and for the original rescaled polynomial, whose first derivatives converge uniformly on bounded sets. A positive coordinate at an interior minimum would have zero partial derivative. This establishes the assertion about the support.

Restricted to this matching, the quadratic form $Q$ is positive definite in $(v,m_0,m_2)$ on $\sum v_i=0$: after eliminating $v$, its remaining matrix has diagonal $108/5$ and off-diagonal $96/5$. The implicit function theorem therefore gives a unique stationary branch through the origin. The penalty vanishes identically on this face. Reflection $i\mapsto3-i$ exchanges the chords and fixes the objective, so $m_0=m_2$, $w_0=w_3$, and $w_1=w_2$. The scaling limit now yields
\[
 \sum_i m_i=\frac{25}{34}h+O(h^2),\qquad X(h)=\frac{3}{85}h+O(h^2).
\]
In particular the triangle density on the minimizing branch runs through an interval $(0,\delta)$.

\subsection{Localization at the pentagon}

Write $a=1/5$, $Y_0=3/25$, and $\lambda_0=8/5$. All class indices are taken modulo five. Our reference graphon $W_0$ has five classes of measure $a$. Its red pairs have index difference $\pm2$, and its blue pairs have index difference $0$ or $\pm1$. We use the known endpoint theorem for triangle-free graphons: $X(W)=0$ implies $Y(W)\geq Y_0$, with equality only for $W_0$ up to weak isomorphism \cite{das,pv,pst}. For the graphon formulation, sample finite graphs from an extremal triangle-free graphon. They are triangle-free almost surely and converge to it in cut distance. The stability theorem and uniqueness of the balanced weighting in \cite[Theorem~1.2]{pst} then give the asserted graphon uniqueness.

Consider any sequence $h\downarrow0$ and take the matching construction $W_*$ at $\lambda=\lambda_0-h$ from the finite optimization. Write $X_*=X(W_*)$. We have $X_*=O(h)$ and $Y(W_*)+\lambda X_*<Y_0$. The strict improvement over $Y_0$ follows also by inserting a sufficiently small red density into one chord of the balanced pentagon, since the ratio of the initial decrease in $Y$ to the initial increase in $X$ is $8/5$.

Put $M=h^{-1/2}$. Choose a graphon $W$ minimizing
\[
 J(W)=Y(W)+\lambda X(W)+M\big(X(W)-X_*\big)^2.
\]
Existence follows from graphon compactness and continuity of homomorphism densities. We have $J(W)\leq J(W_*)<Y_0$. In particular $X=X(W)>0$ by the endpoint theorem. The bound on $J$ gives $X\to0$. Each cut-convergent subsequence of these minimizers has a limit with $X=0$ and $Y\leq Y_0$. Endpoint uniqueness therefore gives $W\to W_0$ in cut distance and $Y\to Y_0$. Consequently $M(X-X_*)^2\to0$. Set
\[
 b=\lambda+2M(X-X_*).
\]
Then $b\geq\lambda-2MX_*=\lambda_0-o(1)$, and $bX=o(1)$ since $MX_*^2=O(h^{3/2})$. Indeed $M(X-X_*)X=M(X-X_*)^2+M(X-X_*)X_*=o(1)$ by Cauchy--Schwarz. The first variation of $J$ at $W$ equals that of $Y+bX$.

After relabeling, partition into sets $A_0,\ldots,A_4$ of measure $a$ on which the $L^1$ distance from the reference pentagon tends to zero. Indeed, cut convergence controls each of the twenty-five block integrals, and on each block the deviation from $W_0$ has one sign. For $z\in[0,1]$, let $T_z$ and $Q_z$ denote the respective rooted red triangle and blue four-clique densities with $z$ as root. To vary the underlying measure, use the probability density $1+\epsilon f$ where $f$ is bounded and has integral zero. The resulting atomless probability graphon can be represented on the unit interval. Differentiation at zero for either sign of $\epsilon$ gives
\[
 3bT_z+4Q_z=3bX+4Y=4Y_0+o(1)\qquad\text{for almost every }z.
\]
Let $q_i(z)=a^{-1}\int_{A_i}(1-W(z,u))\,du$. In computing $T_z$ and $Q_z$, replace only the edges among the other sampled vertices by those of $W_0$. The total error is at most three times $\|W-W_0\|_1$, uniformly in $z$, by telescoping the products. Thus
\begin{align*}
 T_z&=2a^2\sum_i(1-q_i(z))(1-q_{i+2}(z))+o(1),\\
 Q_z&=a^3\sum_i\big(q_i(z)^3+3q_i(z)q_{i+1}(z)(q_i(z)+q_{i+1}(z))\big)+o(1).
\end{align*}
As $b\geq\lambda_0-o(1)$ and $0\leq T_z\leq1$, we have $3\lambda_0 T_z+4Q_z\leq 4Y_0+o(1)$ uniformly up to a null set. Lemma~\ref{lem:profile} and compactness of $[0,1]^5$ show that each $q(z)$ is within $o(1)$ of one of the five pentagon rows, uniformly up to a null set.

Assign $z$ to the class $V_i$ corresponding to its nearest pentagon row, using any fixed rule for ties. On each original $A_i$, the mean distance to its own row is $o(1)$ by $L^1$ convergence. Hence $|V_i\mathbin\triangle A_i|=o(1)$ for every $i$. On the new classes, every row has total $L^1$ error $o(1)$ from its assigned row, uniformly outside a null set. In particular $|V_i|=a+o(1)$.

For almost every pair $z,w$, let $T_{zw}=\int W(z,u)W(w,u)\,du$, and put
\[
 Q_{zw}=\iint (1-W(u,v))\prod_{s\in\{u,v\}}(1-W(z,s))(1-W(w,s))\,du\,dv.
\]
The edge derivative is $D_{zw}=3bT_{zw}-6Q_{zw}$. Variations of $W$ in the two allowed directions show $D_{zw}\leq0$ wherever $W(z,w)>0$ and $D_{zw}\geq0$ wherever $W(z,w)<1$, up to null sets. For example, testing the decrease $W\mapsto W-\epsilon W\mathbf{1}_E$ on arbitrary symmetric measurable sets $E$ gives the first assertion. The uniform row bound and global $L^1$ bound imply that $(T_{zw},Q_{zw})$ differs by $o(1)$ from its reference value, uniformly over almost all pairs of each given class type. Those values are
\[
\begin{array}{c|ccc}
 j-i & 0 & \pm1 & \pm2\\ \hline
 T_{zw} & 2/5 & 1/5 & 0\\
 Q_{zw} & 7/25 & 4/25 & 1/25 .
\end{array}
\]
Some positive-measure set of internal or chord pairs must have $W>0$, since the other pairs alone span no triangle. On these pairs $T_{zw}\geq1/5-o(1)$, and the sign of $D_{zw}$ implies $b=O(1)$. On internal pairs $D_{zw}\geq 3\lambda_0(2/5)-6(7/25)-o(1)>0$, and on the original red pairs $D_{zw}=-6/25+o(1)<0$. Therefore all internal pairs are blue and all original red pairs are red. The positivity of $X$ forces red edges on some chord, which in turn gives $3b(1/5)\leq6(4/25)+o(1)$. In particular $b=\lambda_0+o(1)$. The only variable blocks of our minimizer are the five chord kernels. The class masses tend to $1/5$, and their red chord degrees are uniformly $o(1)$ outside a null set.

\subsection{Arbitrary bipartite graphons on the five chords}
Write $F_\lambda(W)=Y(W)+\lambda X(W)$. Consider a graphon with the five classes described above, with
$w_i=1/5+o(1)$, all red edges inside classes absent, and all red edges
between classes at cyclic distance two present. On a pair $(i,i+1)$,
let $A_i$ be the red graphon, endowed on each side with the conditional
probability measure of the class, and let $m_i$ be its mean. Assume the
red degrees on both sides of every such pair are at most $\eta=o(1)$
almost everywhere. All sums and subscripts below are modulo five.
Write $d_i^-$ and $d_i^+$ for the two red degrees seen by a vertex of
class $i$, towards classes $i-1$ and $i+1$, respectively. Their means
are $m_{i-1}$ and $m_i$. Write $V_i^\pm=\operatorname{Var}(d_i^\pm)$
and $C_i=\operatorname{Cov}(d_i^-,d_i^+)$. Comparing with the graphon
on the same classes in which $A_i\equiv m_i$, the triangle formula gives
\[
 X-x(w,m)=6\sum_i w_{i-1} w_i w_{i+1} C_i.
\]
Indeed, the only terms that change involve a path of two variable pairs.

To compare the blue four-clique densities, first consider the contribution
from three vertices in one class and one in its neighbour. If $D$ is the
red degree of the single vertex into the class containing the other three
and $m=\mathbb E D$, then
\[
 \mathbb E(1-D)^3-(1-m)^3
 =3(1-m)\operatorname{Var}(D)-\mathbb E(D-m)^3
 \ge (3-4\eta)\operatorname{Var}(D).
\]
The contribution from two vertices in each of two neighbouring classes
requires a bound for the four-cycle density of the blue bipartite graphon
$T=1-A_i$. Set $b=1-m_i$, and denote its centred degrees on the two
sides by $f$ and $g$. As an operator between the conditional
$L^2$ spaces, relative to the splitting into constants and mean-zero
functions, $T$ has block form
\[
 T=\begin{pmatrix}b&g^*\\f&H\end{pmatrix}.
\]
Here $H$ is the compression of $-A_i$ to the two mean-zero subspaces.
Cauchy--Schwarz and the row and column degree bounds give
$\|A_i h\|_2^2\le\eta\int A_i(s,t)|h(t)|^2\,ds\,dt
\le\eta^2\|h\|_2^2$, so $\|H\|_{\rm op}\le\eta$.
Expanding the squared Hilbert--Schmidt norm of $TT^*$ gives
\[
 \begin{split}
 t(C_4,T)
 &= (b^2+\|g\|_2^2)^2+2\|bf+Hg\|_2^2
       +\|ff^*+HH^*\|_{\rm HS}^2\\
 &\ge b^4+(2b^2-2b\eta)(\|f\|_2^2+\|g\|_2^2).
 \end{split}
\]
Both squared norms in the last parentheses are red-degree variances.

In $Y$, the coefficient of a three-one term with its single vertex in
$i$ and the other vertices in $j$ is $4w_iw_j^3$.
The coefficient of the two-two term is $6w_i^2w_j^2$.
All remaining terms are independent of the variable pairs. Consequently,
uniformly as $w_i\to1/5$ and $\eta\to0$,
\[
 Y-y(w,m)\ge (c-o(1))\sum_i(V_i^-+V_i^+),
 \qquad c=24/625.
\]
For $\lambda\to8/5$ the coefficient $B_i=6\lambda w_{i-1}w_iw_{i+1}$
of $C_i$ in $\lambda X$ satisfies $B_i=2c+o(1)$. Choose
$a=c-o(1)>0$ so that the preceding lower bound holds with coefficient
$a$ and $2a\le\min_i B_i$. The contribution to the difference in
$F_\lambda$ from the variances and covariance in class $i$ is at least
\[
 a\operatorname{Var}(d_i^-+d_i^+)+(B_i-2a)C_i
 \ge -(B_i-2a)m_{i-1}m_i.
\]
The final inequality uses $\mathbb E(d_i^-d_i^+)\ge0$. Thus
\[
 F_\lambda\ge y(w,m)+\lambda x(w,m)
      -o(1)\sum_i m_{i-1}m_i .
\]
In particular, when the positive variable pairs form a matching, the
constant graphon on each of these pairs attains the resulting lower
bound for the prescribed $w,m$.

\subsection{Completion of the proof}
Let $W_*$ be the matching construction minimizing the finite weighted
objective at $\lambda=8/5-h$. For any sequence $h\downarrow0$, take
arbitrary global minimizers $W$ of the penalized objective $J$. Then
\[
 F_\lambda(W)\le J(W)\le J(W_*)=F_\lambda(W_*).
\]
Localization shows that their masses $w_i$ tend to $1/5$ and their chord degrees tend to
zero uniformly outside null sets. By the variance estimate, for some
$\epsilon=o(1)$, $\epsilon\ge0$, we have
\[
 F_\lambda(W)\ \ge\ y(w,m)+\lambda x(w,m)
                   -\epsilon\sum_i m_im_{i+1}.
\]
The finite optimization puts the right-hand side at least
$F_\lambda(W_*)$ throughout a fixed neighbourhood of the balanced
pentagon. Thus for all sufficiently small $h$ every inequality here is
an equality. In particular every minimizer of $J$ has the optimal masses
and matching support. On that support the triangle count depends only
on the two chord means. In the blue count each star term is at least its
constant-kernel value by Jensen's inequality, and each four-cycle term
is at least its constant-kernel value by the operator identity above.
The equality mechanism is the bipartite four-cycle criterion for
quasirandomness, familiar from Chung, Graham and Wilson \cite{cgw};
the displayed identity also gives the quantitative variance estimate
needed for the five competing chords.
Equality in the latter for $b>0$ forces $g=0$, then $f=0$, then $H=0$.
Consequently the two kernels are constant almost everywhere. All
minimizers of $J$ are therefore weakly isomorphic to $W_*$. At $X=X_*$
the penalty vanishes and the linear triangle term is fixed, so any
graphon attaining or improving on $Y(W_*)$ there also minimizes $J$.
This proves optimality and uniqueness at $X_*$. The analytic inverse
function theorem applied to $h\mapsto X_*(h)$ gives the interval in
Theorem~\ref{thm} for sufficiently small $x$. Appendix~\ref{ap:explicit} supplies the stated numerical interval.

On the matching face, reflection gives the variables $A,B,C,p$ of
\eqref{eq:w}. At fixed $x$, small changes of $A,B$ are admissible
with $p=x/(12A^2B)$. Thus the minimizing pair solves the two equations in
the theorem. Direct differentiation at the balanced point gives
\[
 \left.\nabla^2G_0\right|_{A=B=1/5}
 =\begin{pmatrix}24/5&48/5\\48/5&24\end{pmatrix}.
\]
This matrix is positive definite, so the equations specify a unique
analytic pair near that point. This proves the exact formula.

Differentiating the stationary equations once gives
\[
 A(x)=\tfrac15-\tfrac{10}{3}x+O(x^2),\qquad
 B(x)=\tfrac15+\tfrac53 x+O(x^2).
\]
Replacing $A,B$ in $G_x$ by these linear approximations changes its
value by $O(x^4)$, by stationarity and a uniform bound on the Hessian.
Expansion of \eqref{eq:g} now gives
\[
 f(x)=\frac3{25}-\frac85x+\frac{85}{6}x^2
                    +\frac{10675}{27}x^3+O(x^4).
\]
For comparison, putting the same small red density $p$ on all five
available pairs and keeping the parts balanced gives
$x=6(p+p^2)/25$ and $y=[1+8(1-p)^3+6(1-p)^4]/125$.
Its quadratic coefficient in $x$ is $15$, compared with $85/6$ on
the extremal branch.

\subsection{The five-variable profile inequality}

\begin{lemma}\label{lem:profile}
For \(q=(q_0,\ldots,q_4)\in[0,1]^5\), with indices modulo \(5\), put
\[
 P(q)=\sum_i(1-q_i)(1-q_{i+2}),\qquad
 Q(q)=\sum_i\bigl(q_i^3+3q_iq_{i+1}(q_i+q_{i+1})\bigr).
\]
Then \(Q(q)+12P(q)\geq 15\), with equality precisely at the five
cyclic shifts of \((1,1,1,0,0)\).
\end{lemma}

\begin{proof}
Subdivide each coordinate at \(1/2\). On the box indexed by
\(h\in\{0,1\}^5\), write \(q_i=(h_i+z_i)/2\), where \(0\le z_i\le1\).
Expand \(48(Q+12P-15)\) in the tensor product of the degree-three
Bernstein bases in the \(z_i\). For a multi-index
\(k\in\{0,1,2,3\}^5\), set
\begin{align*}
 U_i&=3h_i+k_i,\\
 V_i&=6h_i^2+4h_ik_i+k_i(k_i-1),\\
 S_i&=2h_i^3+2h_i^2k_i+h_ik_i(k_i-1)+2\mathbf1_{\{k_i=3\}} .
\end{align*}
These are the univariate coefficients of \(6q_i\), \(24q_i^2\),
and \(16q_i^3\), respectively. Indeed, the coefficient of \(z_i^j\)
at index \(k_i\) is \(\binom{k_i}{j}/\binom{3}{j}\).
The coefficient of the product polynomial is therefore
\[
 -720+\sum_i\left(3S_i+U_iV_{i+1}+V_iU_{i+1}
               +16(6-U_i)(6-U_{i+2})\right).
\]
The integer check below verifies nonnegativity of all \(32\,768\)
coefficients, and identifies the subbox vertices where the value is
zero. At a subbox vertex one has \(k_i\in\{0,3\}\) and
\(2q_i=h_i+k_i/3\). Thus the doubled zero vertices are exactly the
rotations of \((2,2,2,0,0)\). On the relative interior of any face
of positive dimension the Bernstein functions belonging to its
vertices have positive weight. At least one vertex of such a face
has a coordinate equal to \(1/2\), and the polynomial is strictly
positive there. This proves the equality assertion as well.

\begin{verbatim}
from itertools import product

I = range(5)
zeros = set()
for h in product(range(2), repeat=5):
    for k in product(range(4), repeat=5):
        U = [3*t+j for t,j in zip(h,k)]
        V = [6*t*t+4*t*j+j*(j-1) for t,j in zip(h,k)]
        S = [2*t**3+2*t*t*j+t*j*(j-1)+2*(j==3)
             for t,j in zip(h,k)]
        c = sum(3*S[i]+U[i]*V[(i+1)%5]+V[i]*U[(i+1)%5]
                +16*(6-U[i])*(6-U[(i+2)%5]) for i in I)-720
        assert c >= 0
        if c == 0 and all(j in (0,3) for j in k):
            zeros.add(tuple(h[i]+k[i]//3 for i in I))
v = (2,2,2,0,0)
assert zeros == {v[i:]+v[:i] for i in I}
\end{verbatim}
\end{proof}

\section{An explicit interval at the pentagon}\label{ap:explicit}

The two-chord formula holds throughout $0<x\le 10^{-100}$.
We record crude constants so that the interval contains a specified
positive rational. The argument below uses only the five-vertex certificate
of Das, Huang, Ma, Naves and Sudakov in addition to the calculations above.

\paragraph{A numerical endpoint stability estimate.}
Suppose $X\le10^{-84}$ and $Y\le3/25$. After a measure-preserving
extension and relabeling, the graphon has $L^1$ distance below $10^{-21}$
from the balanced pentagon. We use the three flag squares
$\Delta_1,\Delta_2,\Delta_3$ of Das, Huang, Ma, Naves and Sudakov,
with blue as their graph colour \cite[Lemmas~4.1--4.3 and Theorem~4.4]{das}.
We give the precise extension to unrestricted graphons because a
competitor here may contain red triangles.

For $\Delta_1$ sample an ordered blue two-edge path with its centre
first and ends $y,z$. The score of a new vertex is its indicator
of a blue edge to $y$ minus the indicator of a blue edge to $z$.
For $\Delta_2$ take a rooted blue triangle and score a new vertex by
$2$ if it has at least two blue neighbours among the roots and by
$-3$ otherwise. In each case average the square of the conditional
mean score multiplied by the indicator of the specified root type.
For $\Delta_3$ use a single root. For two independent extension vertices,
the pair consisting of the root's blue degree in the triple and the
indicator of a blue edge between those two vertices determines its flag.
In the order $Z_1,\dots,Z_5$ these pairs are
$(1,0),(0,1),(2,0),(1,1),(2,1)$, respectively. Give the remaining
pair $(0,0)$ zero in the three scores. If $p_i$ are the five conditional
flag probabilities, write $r_1=p_1-2p_2$,
$r_2=6p_2-7p_3+8p_4-6p_5$ and $r_3=2p_2+3p_3-2p_5$. Then
$\Delta_3=\int (r_1^2+r_2^2/16+11r_3^2/80)$.

The following five-vertex inequality holds on every graphon:
\[
 Y+\frac{34}{5}X\ge
 \frac3{25}+2\Delta_1+\frac{2}{25}\Delta_2+\frac15\Delta_3
 +\frac{2}{15}p_{\rm ind}(2K_2,W).
\]
Here the last density is the probability of an induced red matching
on four sampled points, equivalently an induced blue four-cycle.
For a host on five labelled vertices, average over all $5!$ orders.
In each square take the product of the two extension scores
using disjoint extension sets conditional on the roots. This has
expectation equal to the averaged square. On all $2^{10}$ hosts
\texttt{verify\_pentagon\_stability.py} checks the displayed
coefficient inequality by exact arithmetic. On red-triangle-free hosts
it also follows directly from the last identity of
\cite[Theorem~4.4]{das}. On the other hosts $34/5$ is the maximum,
over the hosts, of the deficit without the $X$ term divided by the
host's triangle density. Thus when $Y\le3/25$ we have
$\Delta_3\le34X$ and $p_{\rm ind}(2K_2,W)\le51X$.
The looser bound $10^5X$ for either quantity suffices below.

Let $z$ be the conditional probability of a red triangle at the root
and $d$ its blue degree.

Put $R=\max(z,|r_1|,|r_2|,|r_3|)$. Because $0\le z\le1$, the three square coefficients in the formula for $\Delta_3$ give
$\int R^2\le X+16\Delta_3<2\cdot 10^6X$ when $X>0$, and the same bound with weak inequality holds when $X=0$.
The flag partition gives $\sum p_i=1-z$,
$d=p_1/2+p_3+p_4/2+p_5$, and $p_2=(1-d)^2-z$. Solving the linear
relations gives
\[
 p_2=-9d/10+7/10-r_1/4-r_2/32-r_3/160-7z/10,
 \qquad p_3=(4d-2+r_3+2z)/5 .
\]
Consequently $|(d-1/2)(d-3/5)|\le R$. We claim that $|d-3/5|\le6000R$. If $R>10^{-4}$ this follows from $|d-3/5|\le0.6$. If $|d-1/2|>5\cdot10^{-4}$, even $2000R$ suffices. In the remaining case, $p_3\le(0.002+0.0003)/5$. Four independent vertices all joined in blue to the root give a blue clique except for probability at most $6p_3$, and the same assertion for four red neighbors has error at most $6z$. This gives $Y\ge d^4+(1-d)^4-6(p_3+z)\ge0.12164>3/25$, a contradiction. Thus
\[
 \int (\deg_{\rm red}(x)-2/5)^2\,dx\le10^{15}X.
\]

There is a fixed lower bound $10^{-17}$ on the probability of an induced red $C_5$ in a specified cyclic ordering. Indeed sample $k=1000$ vertices and their edges. The probability some root has red degree below $0.399$ in the graphon is at most $10^9\cdot10^{15}X$. Given the position of a root having degree at least $0.399$, its sampled degree is binomial, so by Hoeffding's inequality \cite{hoeffding} the total failure probability for minimum sampled degree at least $0.29k$ is at most
\[
 10^{24}X + k \exp[-2(0.399(k-1)-0.29k)^2/(k-1)]<10^{-6}.
\]
Triangle-freeness fails with probability at most $k^3X$. The sampled blue four-clique density has expectation $Y$, so with probability at least $1-0.12/0.124>0.032$ it is below $0.124$. The three properties simultaneously hold with probability exceeding $0.03$. Every bipartite graph has blue four-clique density at least $2\binom{500}{4}/\binom{1000}{4}>0.124$.
In a non-bipartite triangle-free graph of this minimum degree a
shortest odd cycle must have length five. Indeed, if its length is
$g\ge7$, any external vertex has at most two neighbors on it: among
three or more cyclic gaps between neighbors some gap is odd and all
are at least two, so that odd gap together with the vertex gives a
shorter odd cycle. The cycle itself is chordless. Degree counting
gives $0.29kg\le 2k$, impossible. The union bound over ordered
five-tuples proves the claimed probability bound.

Condition on a randomly selected induced cyclic five-tuple, called
the anchors. Its indices here run in red cycle order. For each anchor the conditional mean-square graphon degree error from $2/5$ is at most $10^{32}X\le10^{-52}$ by removing the conditioning from the numerator. Therefore with conditional probability exceeding $0.99$ every anchor degree is within $10^{-24}$ of $2/5$. Sample for each outside point its five independent adjacencies to the anchors, forming a measurable partition on a product extension of the original probability space; the graphon on this space ignores the auxiliary coordinates. The expected mass of points red-adjacent to two successive anchors is at most $5X/10^{-17}$. For an outside pair, the expected probability that it forms a red triangle with an anchor or forms an induced red matching with two anchors is at most $(5X+10\cdot10^5X)/10^{-17}$. These follow by dropping the conditioning event from the numerator. Thus we may fix anchors with the stated degrees and the sum of the error masses at most $10^{-50}$, by Markov's inequality.

Outside the first error set each point has at most two red anchor
neighbors. The total expected number of its red anchor neighbors is
at least $2-5\cdot10^{-24}$. Thus except for mass $10^{-23}$, each
point sees exactly two nonconsecutive anchors, the neighbors of a
unique cycle index; assign it this index. Assign the remaining points
arbitrarily. If two good points in equal or nonconsecutive classes
are joined in red they form a triangle with a common anchor. If two
good points in consecutive classes are joined in blue they form
an induced red matching with two anchors: for classes 0 and 1 use
anchors 4 and 2. The total wrong-edge mass is below $3\cdot10^{-23}$.
Each anchor degree differs from the sum of its two neighboring class
masses by at most $10^{-23}$. Inverting the five-cycle adjacency
matrix (all inverse entries have absolute value $1/2$) shows each
class has measure within $4\cdot10^{-23}$ of $1/5$. Moving mass to balance
the five classes increases the $L^1$ discrepancy by less than
$3\cdot10^{-22}$. This proves the numerical estimate.

\paragraph{Uniform finite optimization.}
Use $v_i=5w_i-1$, $\sum v_i=0$, $S=\sum m_i$, and the scaled polynomial
$G=625(F_h-3/25-\epsilon\sum m_i m_{i+1})$ from the five-class
optimization. Take
\[
 0\le h\le10^{-98},\quad 0\le\epsilon\le10^{-3},
 \quad \|v\|_2\le10^{-18},\quad m\ge0,\quad S\le10^{-25}.
\]
Its coefficient sum in absolute value, as a polynomial in $v,m,h$,
is below $10^5$ for each indicated $\epsilon$. This follows by replacing
the coefficients of $1+v_i$ and $1-m_i$ by absolute values in the
displayed formulas for $X,Y$ and evaluating at all ones. Its total
degree is at most eight. Each third partial is bounded by $8^3 10^5$
on the unit cube. The operator norm of the difference between the
Hessian in $(v,m)$ and its value at $(0,0,0)$ is below $10^{-8}$
throughout the displayed domain (sum over the eleven variables and
the ten rows); the exact quadratic penalty is retained at both points.

On $\sum v_i=0$ the weight Hessian has least eigenvalue $>5$, by the
matrix $2A$ above. The projected weight gradient at $v=0$ has norm
$\le1000 S$ since it vanishes for $m=0$, and the mixed Hessian
has norm below $1000$. The minimizer in $v$ at each $m$ is unique and
interior (the radial derivative is positive at the boundary), so
eliminate $v$ and call the resulting objective $H(m)$.
Its Hessian differs entrywise by less than $1/10$ from
$2R$ with $625\epsilon$ subtracted from the two neighboring entries
of each row. Indeed, apply the Schur-complement formula to the Hessian:
each of the three blocks changes by $<10^{-8}$, the mixed block
norm is $<1000$, the inverse weight block norm is $<1$, and its change
is $<10^{-8}$ by the resolvent identity. Also
$H(0)=0$ and $\partial_iH(0)=-30h$ for each $i$.

All entries of $\nabla^2H$ lie between 38 and 50. Integration on
the segment from 0 to $m$ gives $H(m)\ge-30hS+19S^2$.
A minimizer therefore has $S<2h$ for $h>0$, and the negative initial
derivative gives $S>0$. Two adjacent coordinates cannot both be positive:
the second derivative in their difference direction is negative, by
$R_{ii}=108/5$, $R_{i,i+1}=24$ and the preceding entrywise bounds.
A single positive coordinate $m_i$ cannot minimize either. Choose
a disjoint chord $j$. Integrating
$H_{ji}-H_{ii}<0$ along the positive $i$-axis, since
$R_{ji}=96/5$, gives $H_j-H_i<0$. Thus the minimizing support is
a matching of size two. Restricted to this matching the reduced Hessian
is positive definite (its limiting least eigenvalue is $24/5$).
The branch is unique up to reflection and rotation and is independent
of $\epsilon$, whose penalty vanishes on this face. The active
gradient equations and the upper Hessian bound give $S\ge30h/50$.
The explicit triangle polynomial now yields
$h/100\le X_*(h)\le2h$. The branch is continuous, including at zero,
by uniqueness on the fixed matching and compactness.

\paragraph{Localization with these constants.}
For $0<h\le10^{-98}$ take the matching branch and minimize the modified penalized functional
\[
 J=Y+(8/5-h)X+M(X-X_*)_+^2,\qquad M=10^{168}.
\]
The function $s\mapsto(s)_+^2$ is continuously differentiable, so its first variations are exactly those from the localization proof, now with $b=8/5-h+2M(X-X_*)_+\ge8/5-h$. As before, $J(W_*)<3/25$ and $X>0$ at the minimizer. Since $X_*\le 2h$, we have $X\le 2h+\sqrt{3/25}\,10^{-84}<10^{-84}$, and $Y\le3/25$. The numerical endpoint estimate gives balanced-template $L^1$ distance at most $L=10^{-21}$. The counting lemma gives $|Y-3/25|\le6L$ and $M(X-X_*)_+^2\le6L$. Writing $z=(X-X_*)_+$, we have
\[
 bX\le2X+2Mz^2+2MzX_*\le2X+12L+4\sqrt{6ML}\,h<2\cdot10^{-20}.
\]
The rooted measure variation and replacement of non-root edges give $Q(q)+12P(q)-15<10^{-16}$ almost everywhere: the upper error before multiplying by $125/4$ is at most $3bX+3h+(3\lambda_0+12)L$.

For clarity, if $q$ has maximum-coordinate distance at least
$d=10^{-3}$ from each ideal row, then $Q(q)+12P(q)-15\ge d^3/25000$.
To see this use the nonnegative degree-three Bernstein certificate and
take the closest subbox vertex, rounding each rescaled coordinate to
its nearer endpoint. If it is nonideal, its coefficient in the polynomial
multiplied by 48 is a positive integer and its Bernstein weight
is at least $2^{-15}$. If it is ideal, one coordinate has distance at
least $d$ from that vertex. Flip just its rounded endpoint. The new
vertex has a coordinate equal to $1/2$, hence is nonideal, and its
weight is at least $(2d)^3 2^{-12}$. This proves the gap.
Every row therefore has distance below $d$ from its assigned ideal.
A point assigned an index other than its old class had original row
error at least $(1-d)/5$, since two ideal rows differ in a coordinate.
The total moved mass is at most $6L$. Thus new weights satisfy
$|w_i-1/5|<6L$, and outside a null set every normalized row degree
error in a new class is $<0.002$. The total $L^1$ row discrepancy from the ideal row on the new partition is at most $d+6L<0.0011$.

The pair derivatives from the localization proof now differ, in each
of $T_{zw},Q_{zw}$, by $<0.003$ and $<0.005$, respectively, from their ideal values. Indeed, telescope the two or four root factors using the row bound $0.0011$. The unrooted pair factor and changes of masses contribute less than $100L$. Since $X>0$ there
are some red edges outside the original red pairs, so
$b\le2/(1/5-0.003)<11$ on using their derivative inequality.
The internal derivative exceeds $1/10$ and the original red-pair
derivative is less than $-1/10$ by the same table. Hence the internal
cells are blue and the original red cells are red everywhere up to
null sets. Only the chord cells are variable, and each chord degree is at most $\eta=0.002$. Since the triangle polynomial's linear contribution counts configurations unchanged by chord kernels and its other terms are nonnegative, $X\ge6(1/5-6L)^3S$, so $S\le22X<10^{-25}$; also $\|v\|_2<10^{-18}$.

Finally, in the smoothing inequality take $a=24/625-0.0002$. The lower coefficient on each variance is at least
\[
 4w_iw_j^3(3-4\eta)+6w_i^2w_j^2(2(1-\eta)^2-2\eta)>a
\]
by $w_i\in[1/5-6L,1/5+6L]$. Each $B_i=6(8/5-h)w_{i-1}w_iw_{i+1}$ satisfies $0\le B_i-2a<0.0005$.
Thus $F_h\ge F_h(w,m)-0.0005\sum m_im_{i+1}$, in the domain
already optimized. The matching graphon attains that minimum, so its
$Y$ is minimal at its $X_*(h)$. As $h$ runs from $0$ to $10^{-98}$,
continuity and $X_*(10^{-98})\ge10^{-100}$ cover the claimed
interval.

\section{An upper bound on the length of the matching branch}\label{ap:cutoff}

The symmetric two-chord construction ceases to be optimal before $x=1/882$.
In fact the analytic continuation of this construction loses first-order
optimality on one of its three absent chords at a density $x_c$ with
\[
 0.00113331 < x_c < 0.00113335.
\]
This bounds the extent of the proven initial branch from above. An earlier
change of global minimizer is possible.

Use $a,b,b,a,c$ for the cyclic class sizes, $c=1-2a-2b$, and put red
probability $p$ on chords $0,2$. Then
\[
 X=12a^2bp,\qquad Y=16b^4-c^4+2(a+c)^4
      +8ab(a^2+b^2)(1-p)^3+12a^2b^2(1-p)^4.
\]
Write $\ell=-Y_p/X_p$. The matching branch solves $G=(Y_a+\ell X_a,
Y_b+\ell X_b)=0$. On adding red probability to chord $3$, the derivative
of $Y+\ell X$ is
\[
 D=6ac\bigl(\ell b(1+p)-2(a+c)^2\bigr).
\]
Indeed, the two possible rooted red triangles use the middle of a red
path, or an adjacent active chord, giving $\partial_{m_3}X=6abc(1+p)$.
The loss of blue four-cliques is $12ac(a+c)^2$. When $D<0$, this is
also a strictly improving direction at \emph{fixed} triangle density:
one can decrease $p$ to compensate because $X_p=12a^2b>0$.

Here are details of the rational enclosures used to continue the branch.
The accompanying script \texttt{verify\_matching\_cutoff.py} contains all
polynomial operations and inequalities. Let $(A,B)$ be the Taylor
polynomials of degree seven for $(a,b)$ at $p=0$. They can be obtained
successively by subtracting
\[
 J^{-1}[p^k]G(A,B,p)\,p^k,\quad
 J^{-1}=\begin{pmatrix}25/24&-5/12\\-5/12&5/24\end{pmatrix}
\]
at order $k$, starting at $A=B=1/5$. For all $0\le p\le0.013$,
the map $T_p(e)=e-J^{-1}G((A,B)+e,p)$ is a contraction on the closed
max-norm ball of radius $r=2\cdot10^{-11}$. Specifically
$\|(T_p)_e\|_\infty<0.112$ there and $\|T_p(0)\|_\infty<r(1-0.112)$.
These statements follow by bounding each polynomial by the sum of the
absolute values of its monomials on the box. The fixed point $e(p)$
thus gives the analytic continuation $(a,b)=(A,B)+e$. Differentiation
of its fixed point equation gives $\lVert e'\rVert_\infty<0.001$.
The resulting bounds on $a,b,a',b'$ give $X'(p)>0$ throughout this interval.

Set $p_1=0.0121337$ and $p_2=0.0121339$. Substitution into $D$ in the
same ball gives $D(p_1)>0>D(p_2)$; its derivative on this interval is
strictly negative. Hence there is a unique zero $p_c\in(p_1,p_2)$, and
the stated bounds follow by enclosing $X(p_1)$ and $X(p_2)$. At
$x=1/882$, the corresponding $p$ lies in $[0.0121386,0.0121391]$,
where $D<-3.4\cdot10^{-8}$. These enclosures establish instability
at the specified rational triangle density as well.

\section{Reproducing the finite checks}\label{ap:checks}
The companion archive contains this manuscript, the figure sources and
the complete finite calculations. Unpack it into an empty directory and
run the commands in \texttt{README.md} with assertions enabled. The
code uses only a C++17 compiler, Python, NumPy and SymPy for the
certificates. The three PNG figures, also included, can be redrawn with
Matplotlib. No optimization solver, downloaded certificate, or network
connection is needed for the checks.

\paragraph{The rooted Schl\"afli profile.}
\texttt{schlaefli\_profile.cpp} constructs the adjacency matrix from the
incidence rules in Section~\ref{sec:rooted}. On a corner $q\in\{0,1\}^{27}$
a bit mask specifies its blue neighbours. The program walks through
the $2^{27}$ masks in Gray-code order, changing just one coordinate
each time. This lets it update the red quadratic and the blue triangle
count by inspecting the neighbourhood of that one vertex.
For each multiplier it records the small corner values, tests every
possible zero, and then checks the face coefficients in
Lemma~\ref{lem:schlaefli-profile}. The output includes 27 zero corners
for each multiplier, 288 maximal blue cliques, and, respectively, 459
and 432 positive corners in the low-value ranges. This verifies the
finite inequality. The induction in that lemma extends it from the
listed faces to all real profiles.

\paragraph{Quadratic and cubic terms.}
\texttt{verify\_left\_schlaefli.py} computes the weight and internal-mean
matrices for the left-hand reduction and checks the three weight orbits.
\texttt{verify\_right\_schlaefli.py} constructs the matrices on the 216
blue pairs, verifies the completed-square identities, and computes the
one-pair expansion over the rationals. To verify the cubic separation,
\texttt{verify\_right\_cubic.py} runs through triples and quadruples of
class labels with repetitions, assigning each multiset its number of orderings.
It expands the triangle and four-clique polynomials to the required degree
and substitutes the matrix $L$. Pair transitivity fixes one index of the
cubic tensor. The other two run through all $216^2$ possibilities.
The smallest mixed coefficient exceeds the diagonal coefficient by exactly
$129/20$. The analytic estimates for arbitrary, possibly nonconstant
kernels are in Section~\ref{sec:cubic}.

\paragraph{Interval and pentagon certificates.}
The left and right endpoint scripts enclose the stationary weight ratios
on consecutive rational parameter intervals by a contracting Newton map.
They bound its derivative on an entire box, enclose the zero, and check
that adjacent boxes follow the same solution. They also certify the sign
of the derivative of the triangle density along the continuation. The
result gives a limit on the range of the construction; global minimality
on the whole continuation would require an additional argument.
\texttt{verify\_pentagon\_profile.py} checks 32,768 Bernstein coefficients.
\texttt{verify\_matching\_cutoff.py} encloses a stationary pentagon
continuation and tests the derivative from adding an absent chord.
The separate script \texttt{verify\_pentagon\_stability.py} checks the extension of the Das et al. five-vertex inequality on every labelled host. The quantitative transfer from the flag identity of
\cite[Theorem~4.4]{das} to the interval $[0,10^{-100}]$ is given
separately in Appendix~\ref{ap:explicit}.

\paragraph{The construction at $1/9$.}
\texttt{verify\_zero\_endpoint.py} gives an independent count in the
17-class construction of Section~\ref{sec:zero}. It groups sampled
triples and quadruples by class multiset, recording how many sampled points
are exceptions or lie in unused sets and how many edge probabilities depend
on $e$. The resulting coefficients through degree two in $e$ are simplified
in $\mathbb Q(\sqrt2)$. They reproduce both the slope and the
second-order upper bound after the change of variable $h=1/9-X$.

\paragraph{The bound at $1/36$.}
The directory \texttt{one\_thirty\_sixth} contains the rational input data,
a standard-library Python verifier and a description of the ordered-root
convention. One run verifies both a universal flag-algebra inequality and
an exactly feasible 24-class upper construction, as explained in
Section~\ref{sec:interior}. Running the certificates checks the stated
finite computations. The variational comparisons, approximation arguments
and deductions of global optimality are mathematical steps in the text.

\paragraph{Origin and review status.}
This is an AI-generated research draft prepared with OpenAI's ChatGPT
in response to a request to extend the known triangle--four-clique
boundary. The cited results, constructions and methods have been
identified where they enter the argument. The new proofs, finite
calculations and diagrams were developed in the course of that exchange.
The supplied certificate programs were executed during preparation. The proposed
proofs and the scope of their novelty await independent mathematical review.

\end{document}